\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Computing the treewidth of planar graphs in time 2 to the power O(sqrt n)},pdfauthor={Tom C. van der Zanden},pdfkeywords={planar graphs, treewidth, potential maximal cliques, exact algorithms}}
\definecolor{navy}{HTML}{24518A}
\definecolor{teal}{HTML}{00745C}
\definecolor{rust}{HTML}{9C4318}
\tikzset{primal/.style={circle,fill=black,inner sep=1.6pt},dual/.style={rectangle,draw=navy,fill=white,inner sep=1.75pt,line width=.75pt},radial/.style={navy,densely dashed,line width=.85pt},row/.style={teal,line width=1.5pt}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\tw}{\operatorname{tw}}
\newcommand{\cost}{\sigma}
\newcommand{\rk}{w}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\eps}{\varepsilon}
\title{Computing the treewidth of planar graphs in time $2^{O(\sqrt n)}$}
\author{Tom C. van der Zanden\\[4pt]
\small Department of Data Analytics and Digitalisation, School of Business and Economics,\\
\small Maastricht University, Maastricht, The Netherlands\\
\small\href{mailto:T.vanderZanden@maastrichtuniversity.nl}{\texttt{T.vanderZanden@maastrichtuniversity.nl}}}
\date{}

\begin{document}
\begingroup
\let\LARGE\Large
\maketitle
\endgroup
\vspace{-1.2em}
\begin{abstract}
Whether the treewidth of planar graphs can be computed in polynomial time is a long-standing open problem. The fastest known algorithm runs in time $2^{O(\sqrt n\log n)}$: since planar graphs have treewidth $O(\sqrt n)$, it suffices to enumerate all $n^{O(\sqrt n)}$ vertex sets of size $O(\sqrt n)$ as candidate potential maximal cliques (PMCs), and to then run the dynamic programming algorithm of Bouchitt\'e and Todinca on them. The previous version of this paper gave a $2^{O(\sqrt n\log\log n)}$-time algorithm, the first algorithm to achieve a better worst-case running time.

We show that the treewidth of an $n$-vertex planar graph can be computed in time $2^{O(\sqrt n)}$. Both algorithms enumerate candidate potential maximal cliques by cutting long paths in the radial graph into short segments. We improve the bound on the number of choices for a segment.

We replace the boundary signatures of the previous algorithm with a direct reduction based on flows and marked tree decompositions. Two radial paths that are shortest within the disk they bound delimit a lens. Further shortest paths divide the lens into sectors. A flow with small vertex loads tells us where a decomposition crosses a sector. We minimise the largest bag size along a path between two prescribed end sets and subtract the size of one end set to obtain the sector's rank. In a sufficiently small lens, if $26$ consecutive sectors support such flows and the largest rank is at most twice the smallest, we can delete one sector and later restore it by copying part of the decomposition.

For a treewidth threshold $k$ in the range of the reduction, we bound the number of simple radial paths of length at most $r$ between two given nodes after preprocessing by $2^{O(r\log(2+n/k^2))}$. Taking $r=\lceil\log n\rceil$ gives the stated running time.
\end{abstract}

\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.8em}}
\makeatother
\endgroup

\begingroup\small
\paragraph{AI use.}
In October and early November 2026 the submitter explored algorithms and hardness for planar treewidth with Claude Fable~5.1 and Claude Opus~5.5. In late November the submitter revisited this work with Claude Fable~5.2, Claude Opus~5.5, GPT-6.2 Astra and GPT-6.2 Sol. Starting from a summary of the earlier work with Claude, GPT-6.2 Sol found the first algorithm in these discussions running in time $2^{o(\sqrt n\log n)}$. Further exchanges between GPT-6.2 Astra, GPT-6.2 Sol and Claude Fable~5.2 led to the $2^{O(\sqrt n\log\log n)}$ bound in the previous version of this paper. Most of the improvements were obtained by the two GPT-6.2 models. Claude Fable~5.2 and Claude Opus~5.5 also assisted with the analysis and writing of that version.

GPT-6.3 Astra found the improved $2^{O(\sqrt n)}$-time algorithm using flows and a bound on the cost of detours. The submitter has gained a good understanding of the $2^{O(\sqrt n\log\log n)}$-time algorithm an believes it to be correct. However, the submitter has not yet studied this improved algorithm. It appears to refine some of the previous ideas, rather than being an entirely new approach. The direct reduction approach (in place of the boundary signatures) is similar to a simplification of the previous algorithm the submitter had already found, checked and understood.

\par\endgroup

\section{Introduction}\label{intro}
Computing treewidth is NP-hard on general graphs~\cite{acp}. It remains NP-hard on graphs of maximum degree three~\cite{cubic}. For planar graphs the complexity of the problem has remained open for many years~\cite{iwpec,gktz,cubic}. Neither a polynomial-time algorithm nor a proof of NP-hardness is known. Grigoriev et al.\ note that no nontrivial exact algorithm for planar treewidth was known, and no improvement of the general parameterised algorithms that exploits planarity~\cite{gktz}. The closely related problem of computing branchwidth on planar graphs admits a polynomial-time algorithm, the ratcatcher algorithm of Seymour and Thomas~\cite{ratcatcher}, later made faster by Gu and Tamaki~\cite{gutamaki}. Writing $b$ for the branchwidth of $G$, we have~\cite{gm10}
\[
 b\le \tw(G)+1\le \max\{\lfloor 3b/2\rfloor,2\}.
\]
For $b\ge2$ the upper bound is at most $3/2$ times $\tw(G)+1$. For $b<2$ the inequality gives $\tw(G)\le1$, and the presence of an edge determines whether the treewidth is one or zero. Thus we obtain a polynomial-time $3/2$-approximation for the minimum possible largest bag size, $\tw(G)+1$. Kammer and Tholey find a tree decomposition of width $O(\tw(G))$ of a planar graph in time linear in $n$~\cite{kt}.

There is a simple subexponential algorithm for planar treewidth. A planar graph on $n$ vertices has treewidth $O(\sqrt n)$~\cite{ft}. Thus it suffices to try all vertex sets of size $O(\sqrt n)$ as bags of a tree decomposition. Arnborg--Corneil--Proskurowski~\cite{acp} (ACP) dynamic programming over this list takes $n^{O(\sqrt n)}=2^{O(\sqrt n\log n)}$ time. The previous version of this paper~\cite{previous} improved this bound to $2^{O(\sqrt n\log\log n)}$. We obtain the following further improvement.

\begin{theorem}\label{main}
Given a planar graph on $n$ vertices, one can compute its treewidth in time $2^{O(\sqrt n)}$.
\end{theorem}

\subsection{Related work}

\paragraph{Exact algorithms and potential maximal cliques.}
The dynamic programming approach goes back to Arnborg, Corneil and Proskurowski~\cite{acp}, whose $O(n^{k+2})$ algorithm works with pairs consisting of a separator and a component. Bouchitt\'e and Todinca~\cite{bt,btlist} showed how to use the potential maximal cliques of the graph as candidate bags. A potential maximal clique (PMC) is a set that occurs as a maximal clique of some minimal triangulation. Bounds on the number of PMCs give exact algorithms for treewidth and minimum fill-in~\cite{fktv,fv}. For example, Fomin and Villanger compute the treewidth of a general graph in time $O(1.7549^n)$~\cite{fv}; see also~\cite{bfkkt} for dynamic programming over vertex subsets. For the decision problem with threshold $k$, only PMCs of size at most $k+1$ matter, and any list containing these suffices. We use this form in Lemma~\ref{bags}.

\paragraph{Separators and PMCs in planar graphs.}
The radial graph and nooses are the standard tools for describing separators of plane graphs~\cite{ratcatcher,bmt}. Minimal separators of a plane graph correspond to cycles in the radial graph~\cite{bmt}, and Mazoit used this to list the minimal separators of a triconnected plane graph~\cite{mazoit}. Fomin, Todinca and Villanger characterised the PMCs of planar graphs by three radial curves with common ends~\cite{ftv}, as reported in~\cite{gktz}. For triconnected plane graphs, Grigoriev, Kobayashi, Tamaki and van der Zanden~\cite{gktz} characterised PMCs in terms of the graph obtained by making the vertices on each face pairwise adjacent. They used this characterisation to enumerate PMCs with polynomial delay. Our Lemma~\ref{steer} is a direct consequence of their characterisation. Kenig~\cite{kenig} gave an algorithm for enumerating small PMCs of general graphs with fixed-parameter delay, and Berg\'e, Limouzy and Schivre~\cite{bls} enumerate all PMCs in output-linear time. Delay bounds control the time between outputs. For our application we also need a bound on the total number of candidates. We obtain such a bound by changing the input graph before enumeration.

Enumerating short nooses, or short curves in the radial graph, is also the basis of the $2^{O(\sqrt n)}$-time algorithms of Dorn, Penninkx, Bodlaender and Fomin for many problems on planar graphs~\cite{dpbf}. Those algorithms run dynamic programming over a sphere-cut decomposition of width $O(\sqrt n)$ and use the planar structure to bound the number of states at each separator. For treewidth no such bound on the number of states is known, which is why we bound the number of candidate bags instead.

\paragraph{Parameterised algorithms.}
Another approach is to parameterise by the treewidth bound. For example, the algorithm of Korhonen and Lokshtanov~\cite{kl} runs in time $2^{O(k^2)}n^{O(1)}$ on general graphs. When $k$ is of order $\sqrt n$, the exponent in this bound is of order $n$. This is precisely the range in which we need to exploit the embedding.

\paragraph{Reduction rules and ladders.}
The preprocessing is related to replacement of subgraphs with a small boundary, as in graph reduction~\cite{bf} and protrusion replacement~\cite{bflpst}. These methods require the replaced part to have bounded treewidth and a boundary of bounded size. That restriction is necessary in general: Treewidth does not have finite integer index~\cite{gajarsky}. Gajarsk\'y et al.\ recover finite index on graphs of bounded treewidth. Their main tool modifies an arbitrary decomposition so that its restriction to one side of the boundary has width at most the treewidth of that side plus the size of the boundary~\cite[Lemma~5.10 of the arXiv version]{gajarsky}. Our slack hypothesis $k\ge\tw(T_0)+2h$ in Lemma~\ref{insert} serves the same purpose. In our setting the size of the boundary grows with $n$, and a subgraph to which the rule applies may itself have large treewidth.

A useful special case to keep in mind is a ladder attached to the rest of the graph at its corners. Kelk, Stamoulis and Wu~\cite{ksw} showed that sufficiently long ladders can be lengthened without changing the treewidth. Marchand et al.~\cite[Theorem~2]{marchand} and Chaplick et al.~\cite{ladder} showed that every ladder can be shortened to length four, and Chaplick et al.\ showed that this is tight. They ask whether such results extend to more complex structures. Here a sequence of disks plays the role of the ladder, with $p$ tracks instead of two rails, and its two ends can have arbitrarily many vertices. Our Lemma~\ref{insert} is such an extension, with weaker constants and a slack hypothesis. Bartier, Bousquet and Mouawad~\cite{bbm} used a similar pattern for token sliding in planar graphs: they reduce the region between consecutive internally disjoint paths with common ends, and then bound the number of such paths in a reduced graph. Their paths need not be shortest, and their rules preserve a different problem.

\subsection{Relation of the techniques to earlier work}\label{sec:techniques}
Three familiar ideas underlie the reduction. Radial layers give disjoint tracks across a disk (Lemma~\ref{tracks}), much as they give concentric cycles in a plane graph~\cite{rs7,lpps,baker}. Flows and balanced separators~\cite{gm,rs2,reed} locate bags where the decomposition crosses these tracks (Section~\ref{guards}). Finally, the insertion argument combines the contraction of tracks used for ladders~\cite{ladder} with the idea of copying part of a decomposition tree from the split operation of Korhonen~\cite{korhonen}. We discuss the connections in detail alongside the proofs.

The following appear to be new: the rank comparison in Lemma~\ref{insert} together with the reuse of a decomposition path, the detour bound (Lemma~\ref{rank}), and the inductive path count of Sections~\ref{count} and~\ref{induction}. The path count refines the excess recursion of the previous version~\cite{previous}.

\subsection{Overview of the algorithm}
The \emph{radial graph} of a plane graph has one node for each vertex and one for each face. Edges represent incidences. By the characterisation in~\cite{gktz}, up to small exceptions, a PMC in a triconnected plane graph is the union of the primal vertices on a radial cycle and a radial path. For a PMC of size at most $k+1$ each has length at most $2(k+1)$.

Fix an integer $r$ and let $P_r$ denote the maximum, over pairs of distinct radial nodes, of the number of simple paths of length at most $r$ between them. As in the previous version, cut a long path at every $r$th node. Record the endpoints, the nodes at these cuts and the segment between each consecutive pair of recorded nodes. The logarithm of the number of candidates is therefore
\begin{equation}\label{checkpoint}
 O\big((1+k/r)(\log n+\log(2+P_r))\big).
\end{equation}
Even a path of length four may have many choices between given ends. For example, take a cycle with a hub on each side, each adjacent to all vertices of the cycle. A radial path can go from one hub via a triangular face to any cycle vertex and then via a second triangular face to the other hub.

The key is to bound $P_r$ \emph{after} preprocessing. With $q$ as the limit on the number of primal vertices in a disk to which the reduction may be applied, the two bounds are
\[
\begin{array}{ll}
\text{Previous version~\cite{previous}}&
  \log(2+P_r)=O\big(r\log r+r\log(2+n/q)\big),\\[2pt]
\text{This paper}&
  \log(2+P_r)=O\big(r\log(2+n/q)\big).
\end{array}
\]
With $r=\lceil\log n\rceil$ and $q=\Theta(k^2)$, the exponent in~\eqref{checkpoint} is $O(k\log(2+n/k^2))$ for $k\ge r$. This is $O(\sqrt n)$ for $k=O(\sqrt n)$.

\paragraph{What changes in the reduction.}
The previous version compared signatures of graphs with a labelled boundary. These signatures were based on the characteristics of Bodlaender and Kloks~\cite{bk}. Here we give a direct proof that a particular part of a disk can be deleted. In particular, none of the signature machinery of the previous version is required.

Consider a disk bounded by two paths between the same radial nodes, both shortest among paths in the closed disk. We call such a disk a \emph{lens}. Further internally disjoint shortest paths divide it into sectors. A tree decomposition of a sector is marked by specifying a path in the decomposition tree with a prescribed set of vertices in its first bag and another such set in its last bag. The \emph{cost} of the sector is the minimum possible maximum bag size along the marked path. The cost of the whole lens is the maximum of its sector costs.

Subtract the size of one prescribed end set from the cost, and call the difference the \emph{rank}. Our rule deletes a sector if we have $26$ consecutive sectors whose ranks differ by at most a factor of two, subject to two further conditions. The disk must be small enough to leave some room in the width bound, and each sector must support a unit flow with small vertex loads. We call such a sector a \emph{guard}. The flow paths need not be shortest or disjoint.

Why compare ranks? Imagine that the costs decrease strictly from left to right. We may find a place in a decomposition where there is room to insert the right part of the disk, but insufficient room for the whole disk. We show how to retain a decomposition of the expensive left part and join it to a new decomposition of the right part. To do so we copy a path in the old decomposition tree. The factor of two ensures that the last bag on the copy fits.

\paragraph{What changes in the count.}
Suppose there are too many paths in a small lens. If many pass through a particular node, we can count them by splitting there. Otherwise, we can divide the disk into sectors each containing at least a fixed fraction of the claimed upper bound. The paths in each sector certify that it is a guard. Since the reduction no longer applies, some sector must have less than half the rank of the disk. A fixed power of the rank in the inductive bound then gives a contradiction.

Two points complicate this argument. First, the paths to be counted need not be shortest. We prove that the rank of a smaller lens can exceed that of the enclosing lens by at most a constant times the extra length of a route through the smaller lens. Second, we must also count paths outside small lenses. For this we select a few shortest paths and split at the first internal encounter with one of them. The prefix avoids the selected paths. This lets us keep the forbidden part of the sphere connected throughout the induction.

\paragraph{Organisation.}
Section~\ref{algorithm} proves Theorem~\ref{main} assuming a reduction and a path count. Sections~\ref{lenses}--\ref{reduction} establish the reduction. Section~\ref{detour} proves the rank inequality. Sections~\ref{count} and~\ref{induction} give the path count.

\section{From short radial paths to treewidth}\label{algorithm}

All graphs are finite and undirected. We suppress loops and parallel edges. A plane graph is given with an embedding on the sphere. We can compute such an embedding in polynomial time. We use \emph{vertex} for a vertex of the original, or primal, graph and \emph{node} for a vertex of a radial graph or of a tree indexing a decomposition. A path is simple unless stated otherwise. Length counts edges. All logarithms are to base two.

\subsection{Candidate bags}

A tree decomposition of a graph $G$ is a tree $T$ with bags $\beta(t)\subseteq V(G)$ for $t\in V(T)$. The bags cover the vertices, the two ends of every edge occur together in some bag, and the nodes whose bags contain a vertex $v$ induce a connected subtree for each $v$. The width is the largest bag size minus one. The treewidth $\tw(G)$ is the minimum width of a tree decomposition of $G$.

We recall the candidate-bag form of the dynamic programme. It allows us to list a superset of the small PMCs without testing individual candidates.

\begin{lemma}\label{bags}
Given $G$, $k$, and a list $\mathcal B$ of sets of size at most $k+1$ containing every PMC of $G$ of size at most $k+1$, one can decide whether $\tw(G)\le k$ in time polynomial in $|V(G)|+|\mathcal B|$.
\end{lemma}
\begin{proof}
A triangulation is a chordal supergraph on the same vertex set. It is minimal if no proper subgraph of it containing $G$ is chordal. If $\tw(G)\le k$, complete all bags of a width-$k$ decomposition to cliques. The result is the intersection graph of subtrees of a tree, hence chordal~\cite{gavril}. By the Helly property of subtrees, every clique has size at most $k+1$. Take a minimal triangulation contained in this completion. Its clique tree gives a decomposition all of whose bags are in $\mathcal B$~\cite{bt}.

It remains to describe the dynamic programme. It is the separator--component programme of Arnborg, Corneil and Proskurowski~\cite{acp}, with the root bags restricted to a list of candidates as in~\cite{bt,fktv}. We may assume $G$ is connected, or use one initial state for each connected component. For every $B\in\mathcal B$ and every component $C$ of $G-B$, make a state $(N_G(C),C)$, identifying a component with its vertex set. Start at $(\varnothing,V(G))$ for a connected graph. At $(S,C)$ try every $B\in\mathcal B$ with $S\subseteq B$ and $B\cap C\ne\varnothing$. Use $B\cap(S\cup C)$ as a root bag. Accept this choice if all states $(N_G(D),D)$ for components $D$ of $G[C\setminus B]$ are accepted. Each $D$ is a component of $G-B$, since all neighbours of $C$ outside $C$ are in $S\subseteq B$. The child states are smaller.

Gluing at the child root bags proves soundness. For completeness, in a decomposition using the listed bags, the nodes meeting a connected set $C$ form a subtree. Starting at a bag containing $S$, the first node of this subtree still contains all of $S$, because each vertex in $S$ has a neighbour in $C$. Its bag is an available choice. For every child the same argument starts at this bag. The table and the time per entry are polynomial in the indicated quantities.
\end{proof}

For a plane graph $J$ write $R_J$ for its radial graph. A \emph{spoke} is an edge of $R_J$ drawn inside the corresponding face of $J$. The cofacial graph on $V(J)$ joins two different vertices if they occur on a common face. For triconnected $J$ this is the latching graph of~\cite{gktz}.

\begin{lemma}\label{steer}
Let $J$ be a triconnected plane graph. Every PMC of size at most $k+1$ is the union of the primal vertices of a cycle and a path in $R_J$, each of length at most $2(k+1)$, with the following exceptions allowed. An arbitrary set of at most three vertices may replace the cycle, and an arbitrary set of at most two vertices may replace the path.
\end{lemma}
\begin{proof}
By Definition~13 and Theorem~21 of~\cite{gktz}, the cofacial graph induced by a PMC is a steering. In particular its vertex set partitions into an induced cycle and an induced path, allowing a singleton path. Lift every edge of either part to two spokes via a common face. In a cycle on at least four vertices, using a face twice would make two nonconsecutive cycle vertices adjacent. The same holds for a path on at least three vertices. Thus the lifts are simple within each part. No disjointness between the two sets of face nodes is needed.
\end{proof}

\subsection{The preprocessing statement}

For an integer $r\ge2$ write $P_r(J)$ for the maximum number of radial paths of length at most $r$ between two fixed distinct nodes of $R_J$. The following proposition isolates the technical part of the proof.

\begin{proposition}\label{preprocess}
Let $\zeta\ge1$ be a constant such that $\tw(G)\le\zeta\sqrt{|V(G)|}$ for planar $G$. Suppose $q\ge4r$ and $\zeta\sqrt q+2r\le k$. Given an $n$-vertex planar graph $G$, one can in time $n^{O(r)}$ produce $O(n)$ triconnected plane graphs $J$, each with at most $n$ vertices, such that $\tw(G)\le k$ if and only if $\tw(J)\le k$ for every output graph. Each output graph satisfies
\begin{equation}\label{target}
 \log(2+P_r(J))=O\big(r\log(2+n/q)\big).
\end{equation}
\end{proposition}

The size limit $q$ ensures that a decomposition of a piece on at most $q$ vertices can carry $2r$ additional vertices without exceeding width $k$. We prove the reduction in Lemma~\ref{normalise} and the count in Theorem~\ref{paths}.

\begin{proof}[Proof of Theorem~\ref{main} assuming Proposition~\ref{preprocess}]
Take $\zeta$ as above~\cite{ft}, increasing it to an integer if necessary. Test each integer threshold $k$ up to $\lfloor\zeta\sqrt n\rfloor$. For $k<\sqrt n/\log n$ use all sets of size at most $k+1$ in Lemma~\ref{bags}. This takes $2^{O(\sqrt n)}$ time. Otherwise set
\[
  r=\lceil\log n\rceil,\qquad q=\left\lfloor(k/(2\zeta))^2\right\rfloor .
\]
For sufficiently large $n$ we have $q\ge4r$ and $r\le k/4$, so Proposition~\ref{preprocess} applies. Bounded values of $n$ can be handled directly.

In each output graph $J$, Euler's formula gives $O(n)$ radial nodes. Enumerate all radial paths of length at most $r$ by depth-first search without repeating nodes. Each nontrivial prefix is itself such a path, so this takes time polynomial in $n$ and $2+P_r(J)$. To list paths of length at most $2(k+1)$ concatenate at most $\lceil 2(k+1)/r\rceil$ entries of the list and discard nonsimple walks. To list cycles, leave off a closing edge and test for it at the end. By Lemma~\ref{steer} it suffices to take unions of the two kinds of primal sets, including the small exceptions, and filter by size. The resulting list and the algorithm of Lemma~\ref{bags} take time
\[
 2^{O\left((1+k/r)(\log n+r\log(2+n/q))\right)}.
\]
Here $q=\Theta(k^2)$. Writing $z=k/\sqrt n$, the function $z\log(2+1/z^2)$ is bounded on $0<z\le\zeta$. Thus $k\log(2+n/q)=O(\sqrt n)$. The preprocessing time is $2^{O(\log^2 n)}$, and the polynomial number of tests does not change the stated bound. Return the least accepted threshold.
\end{proof}

\section{Lenses, tracks and marked decompositions}\label{lenses}

We work in a simple triconnected plane graph $J$. Draw $R=R_J$ on the same sphere. Its edges meet the primal graph only at primal ends. Each primal edge is a diagonal of a quadrilateral face of $R$. For a closed disk $H$ bounded by a simple radial cycle, write $R\cap H$ for the radial graph drawn in the closed disk. We also use $H$ for the primal graph consisting of all vertices and edges drawn in the disk, including the primal boundary vertices. The primal graphs in the disk and its closed complement intersect exactly in the primal boundary vertices.

\subsection{The geometry of a lens}

\begin{definition}
A \emph{lens} of height $h$ with ends $x,y$ is a closed disk whose boundary consists of two internally disjoint $x$--$y$ paths of length $h$, both shortest in $R\cap H$. We call the two paths the left and right sides. The ends can be primal vertices or face nodes. A shortest path is also called a geodesic.
\end{definition}

The \emph{level} of a radial node in $H$ is its distance from $x$ in $R\cap H$. An $x$--$y$ geodesic visits levels $0,\ldots,h$ in order. The primal ends form the set $D$ of \emph{apices}. The internal primal nodes of a side are its \emph{ports}. Write $L$ and $R'$ for the left and right port sets, ordered by level. Set
\[
 c=|D|,\qquad p=|L|=|R'|,\qquad S=L\cup R'\cup D,\qquad a=p+c .
\]
By alternation $|S|=2p+c=h$. The \emph{left pin} is $L\cup D$ and the \emph{right pin} is $R'\cup D$. Each has size $a$. In the primal graph we call $S$ the boundary and its vertices the terminals.

Subdivide the disk by internally disjoint $x$--$y$ geodesics, including the two sides. They are linearly ordered from left to right. Consecutive paths delimit \emph{sectors}. The union of any nonempty interval of sectors is a \emph{strip}, itself a lens of height $h$. Adjacent sectors share the ports of their common side and $D$. Nonadjacent sectors meet only in $D$. Their primal edge sets are disjoint.

\begin{lemma}[Tracks]\label{tracks}
For each internal level $t$ occupied by primal vertices there is a simple primal path $Q_t$ at level $t$ joining the two outer ports of that level. It meets each dividing path precisely at its level-$t$ port, in the order of the subdivision. The $Q_t$ are pairwise vertex-disjoint. Each vertex of $Q_t$ has distance at least $h-t$ from $y$ in $R\cap H$.
\end{lemma}
\begin{proof}
Split the radial quadrilaterals by their primal edges. For a fixed $t$, colour a triangle light or dark according as the level of its unique face node is below or above $t$. Parity precludes equality. Triangles sharing a spoke have the same face node. A colour change can therefore occur only at a primal edge. Both endpoints of such an edge have level $t$, since each is adjacent to face nodes on opposite sides of the threshold.

Consider the subgraph of edges separating the colours in a single sector. At each interior vertex read the colours cyclically, obtaining an even number of changes. At each boundary vertex read them in linear order inside the sector. The extreme triangles have opposite colours precisely at the two level-$t$ ports. These are the only odd-degree vertices, so there is a simple path between them. The only possible contacts of this path with the radial sides are its two ends.

Concatenating the paths in sector order gives $Q_t$. Disjointness follows from the levels. Since $\dist_{R\cap H}(x,y)=h$, the triangle inequality gives the distance bound from $y$.
\end{proof}

Lemma~\ref{tracks} is a relative version of a classical fact: the vertices at a fixed radial distance from a vertex of a plane graph contain disjoint cycles separating it from all vertices further away~\cite{rs7,lpps}. Layering by radial distance also underlies Baker's technique~\cite{baker}. Here the distance is measured inside the lens, and the level sets give paths across the lens instead of closed cycles.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.02cm,y=.75cm,font=\small]
\begin{scope}
\fill[navy!8] (-1.6,0)--(0,1.35)--(1.6,0)--cycle;
\fill[teal!13] (-1.6,0)--(0,-1.35)--(1.6,0)--cycle;
\draw[radial] (-1.6,0)--(0,1.35)--(1.6,0)--(0,-1.35)--cycle;
\draw[row] (-1.6,0)--(1.6,0);
\foreach \x in {-1.6,1.6}{\node[primal] at (\x,0) {};}
\node[dual] at (0,1.35) {};\node[dual] at (0,-1.35) {};
\node[left] at (-1.65,0) {$t$};\node[right] at (1.65,0) {$t$};
\node[right] at (.09,1.35) {$t-1$};\node[right] at (.09,-1.35) {$t+1$};
\node at (0,-2.14) {(a) One radial face};
\end{scope}
\begin{scope}[xshift=7.6cm]
\foreach \i in {-3,-1,1,3}{
\draw[radial] (0,1.64)--(\i,.88)--(\i,0)--(\i,-.88)--(0,-1.64);
\node[dual] at (\i,0) {};}
\foreach \y/\s in {.88/1,-.88/3}{
\draw[row] (-3,\y)--(-2,\y+.15)--(-1,\y)--(0,\y-.13)--(1,\y)--(2,\y+.12)--(3,\y);
\foreach \i in {-3,-1,1,3}{\node[primal] at (\i,\y) {};}
\foreach \i/\off in {-2/.15,0/-.13,2/.12}{\node[primal] at (\i,\y+\off) {};}
\node[right,teal] at (3,\y) {$Q_{\s}$};}
\node[dual,label=above:$x$] at (0,1.64) {};
\node[dual] at (0,-1.64) {};\node[below right] at (.03,-1.6) {$y$};
\node at (0,-2.47) {(b) Three sectors};
\end{scope}
\end{tikzpicture}
\caption{Circles denote primal vertices and squares denote face nodes. In (a) the two colours meet along a primal edge at level $t$. In (b) the tracks are drawn solid, and the four geodesics are dashed. Only the paths used in the argument are shown.}\label{fig:tracks}
\end{figure}

A \emph{row} is a track $Q_t$ or a singleton consisting of an apex, at level $0$ or $h$. There are $a$ rows. A track is a proper arc across the disk, separating $x$ from $y$. The same is true of its restriction to each strip. Every radial $x$--$y$ path in the strip meets it, possibly at a port, and can meet it only at primal vertices. The tracks occur in increasing level order from $x$ to $y$, as seen on either side. When we restrict a subdivision to a strip we retain the original tracks. The lower bounds $t$ and $h-t$ on the two distances continue to hold under restriction.

\subsection{The cost of passing through a lens}

Two elementary facts about tree decompositions will be used repeatedly. The nodes whose bags meet a connected subgraph form a subtree, by edge coverage and the connectedness condition. Also, given a minor model, we may replace each bag by the set of vertices whose branch sets it meets. This gives a decomposition of the minor on the same tree, with no increase in bag size. We call this operation \emph{projection}.

\begin{definition}\label{marked}
A \emph{marked decomposition} of $H$ is a tree decomposition together with a path $P$ of its tree whose first bag contains the left pin and whose last bag contains the right pin. The path may be a single node. Define
\[
  \cost(H)=\min_{(T,\beta,P)}\max_{t\in V(P)}|\beta(t)|,\qquad
  \rk(H)=\cost(H)-a .
\]
We call these numbers the \emph{cost} and the \emph{rank} of $H$, respectively.
\end{definition}

Thus the cost counts vertices, without subtracting one. Only the marked path is charged. Charging only part of a decomposition is similar in spirit to the torso tree decompositions covering a set of Korhonen and Lokshtanov~\cite{kl}, where only the bags covering a given set matter. We are not aware of an earlier definition of a cost measured along the path between two prescribed bags. Since we can put the entire boundary in one bag and attach the remaining graph there, $a\le\cost(H)\le h$ and $0\le\rk(H)\le p$.

\begin{lemma}\label{composition}
If $H$ is subdivided into sectors $H_1,\ldots,H_m$, then
\[
      \cost(H)=\max_{1\le i\le m}\cost(H_i).
\]
There is a marked decomposition attaining $\cost(H)$ in which every bag off the marked path has size at most $\tw(H)+1+\cost(H)$.
\end{lemma}
\begin{proof}
Join marked decompositions of the sectors in sequence by adding a tree edge from the last marked node of each to the first marked node of the next. The two bags contain their entire common pin, and each apex occurs throughout the combined marked path. This proves the upper bound.

For the other direction fix $H_i$. Extend each left port of $H_i$ to the left side of $H$ along its track, and extend its right ports to the right in the same way. These extensions, together with singleton branch sets for all remaining vertices of $H_i$, form a minor model in $H$. Projection preserves the two required pins on the marked path. This proves the equality.

For the last assertion take a decomposition attaining the cost and let $U$ be the union of the bags on its marked path. Each component of $H-U$ occurs in a single branch off the path. Its entire neighbourhood occurs in the bag where that branch attaches. Also every edge with both ends in $U$ is covered on the path, since any such edge covered in a branch is covered at the attachment node. Keep the path. For each component hang an optimal decomposition of that component at the appropriate node, adding its neighbourhood to all its bags. This gives the claimed size bound. The same re-decomposition of the parts hanging off a fixed set appears in the proof that treewidth has finite integer index on graphs of bounded treewidth~\cite[Lemma~5.10 of the arXiv version]{gajarsky}.
\end{proof}

\begin{lemma}\label{compute}
The cost of a lens of height $h$ in an $n$-vertex triconnected plane graph is computable in $n^{O(h)}$ time.
\end{lemma}
\begin{proof}
The algorithm combines two standard formulations. Along the marked path we sweep the vertices from a past set into a future set, as in the vertex separation formulation of pathwidth~\cite{kinnersley}. Off the path we move whole components at once, as in the separator--component dynamic programme of~\cite{acp}.

For each $s$ from $a$ to $h$, test reachability in the following state graph. A state partitions the vertices of $H$ into a past set, a bag $B$ of size at most $s$, and a future set. No edge may join the past to the future. Start with empty past and the left pin as bag. End with empty future and the right pin as bag. The allowed operations, each required to produce a valid state, are
\begin{enumerate}
\item introduce a future vertex into the bag,
\item forget a bag vertex into the past, or
\item move a component of $H-B$ lying in the future directly to the past.
\end{enumerate}
For the third operation attach a leaf bag containing the component and its neighbourhood. This constructs a marked decomposition along any successful sequence. Conversely, in a marked decomposition every component missing the marked path has its neighbourhood in a single path bag, as in Lemma~\ref{composition}. Perform the third operation there. Between consecutive bags forget before introducing. Add the prescribed pins as end bags. These operations realise the decomposition within the same bound on the marked bags.

For a fixed $B$ there are only $O(h)$ components of $H-B$. At most $h$ meet $S$. Each remaining component is also a component of $J-(S\cup B)$, since an edge cannot leave the disk without meeting a boundary vertex. By triconnectivity, each has at least three neighbours in $S\cup B$, except possibly when it is the only component of $J-(S\cup B)$. Contract these components and keep just their incidences with $S\cup B$, suppressing parallel edges. The edge bound for a simple bipartite planar graph gives $O(|S\cup B|)=O(h)$ contracted vertices. Thus each bag has only $2^{O(h)}$ assignments of components to past and future. This proves the running time.
\end{proof}

\section{Guards}\label{guards}
In this section and the next we assume $p\ge1$. The purpose of a guard is to identify where a tree decomposition crosses a strip. We shall place a probability distribution on certain vertices of the guard, called \emph{marks}. A small separator cannot isolate much of this mass from the boundary. We first specify a condition in the radial graph, then derive this conclusion in the primal graph.

Using a flow with bounded vertex loads in place of a bramble or a well-linked set is a familiar idea. Grohe and Marx relate treewidth, balanced separators and concurrent flows~\cite{gm}, and flow-based certificates of well-linkedness are standard in routing~\cite{reed,cks}. Our version differs in two respects. The capacities decay with the distance from the ends of the sector, so that a separator near the middle of a guard blocks almost nothing. We also need a single mark per walk from which every row can be reached.

\subsection{From radial flows to primal walks}
For a sector $G$, let
\[
  \lambda_G(v)=\min\{\dist_{R\cap G}(x,v),\dist_{R\cap G}(v,y)\},
  \qquad \rho(t)=\min\{t,h-t\}.
\]
Thus $\lambda_G(v)$ is a distance in the closed sector, while $\rho(t)$ is the depth of a row. At every vertex of row $t$ in $G$ we have $\lambda_G(v)\ge\rho(t)$.

\begin{definition}\label{guarddef}
Fix $\eps=10^{-6}$. A sector $G$ is a \emph{guard} if there is a unit flow from $x$ to $y$ in $R\cap G$ subject to the internal node capacities
\begin{equation}\label{capacity}
     \frac{\eps}{(1+\lambda_G(v))^2}\qquad(v\ne x,y).
\end{equation}
\end{definition}

We need only the component containing the ends. Vertex splitting and rational maximum flow give a polynomial-time test. The flow may use arbitrary paths. In particular a probability distribution on radial paths certifies the condition if the probability of visiting each internal node is at most its capacity.

\begin{lemma}[Marked walks]\label{columns}
In a guard $G$ there is a distribution on primal walks, each meeting every row in $G$, with a distinguished occurrence of a vertex called its mark. It has the following properties.
\begin{enumerate}
\item For every nonapex primal vertex $v$, the probability that a walk visits $v$ is at most $20\eps/(1+\lambda_G(v))^2$.
\item From its mark the walk has a subwalk to each track $Q_t$ avoiding all apices and using only vertices with $\lambda_G\ge\rho(t)$. It has a subwalk to each apex avoiding every other apex.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Ordering the flow paths.}
Cancel cycles in a rational flow, including flow in opposite directions on one edge. Multiply by a common denominator $N$ and draw the integral units as parallel strands along each edge. At each internal node match entering and leaving strands without crossings. This is possible by repeatedly matching adjacent strands of opposite type in their cyclic order. Such uncrossing of flow paths in planar graphs is standard; see~\cite{cnps} and the references there. The support is acyclic, so the resulting $N$ strands trace simple paths from $x$ to $y$. Give them equal mass. Resolving their coincidences within small vertex disks and narrow edge neighbourhoods orders them from one side of the sector to the other. We may enlarge the sector slightly along the two sides, fixing $x$ and $y$, so that all strands are proper arcs.

For an internal node $v$, the set $I_v$ of indices of strands visiting $v$ is an interval. Indeed, the small disk at $v$ misses every strand avoiding $v$. Such a strand cannot separate two strands meeting the disk. If $v$ and $f$ are adjacent internal nodes, no strand missing both can separate their disks, by the spoke joining them. Thus if $I_v,I_f$ are both nonempty, they overlap or are consecutive. If $I_v$ is empty, the disk at $v$ occupies one gap in the order, possibly an extreme gap. Each nonempty $I_f$ for a neighbour $f$ reaches that gap. Equivalently, on either side of the gap the distance in the order from any member of $I_f$ to the gap is at most $|I_f|$.

\smallskip\noindent
\emph{Passing to the primal graph.}
For each passage through an internal face node, replace the two spokes by a boundary arc of that face between the two primal neighbours of the passage. Choose the arc inside the closed sector. At an interior face node the whole face is available. At a boundary face node the spokes in the sector occur in a linear interval, and we take the arc corresponding to the subinterval between the two spokes. To see that it is available, recall that each pair of consecutive spokes of the face bounds a triangle with a primal edge. The radial boundary does not cut the interior of such a triangle. At a face endpoint drop the first or last spoke.

A vertex $v\notin D$ on the resulting walk was either visited by the strand or inserted at an incident internal face node. By the interval property, the union of all these possible strand indices has size at most
\[
 |I_v|+2\max_{f}|I_f|,
\]
where the maximum is over incident internal face nodes and is zero for an empty set. This estimate has no dependence on the degree of $v$. Adjacent values of $\lambda_G$ differ by at most one, so $1+\lambda_G(f)\ge(1+\lambda_G(v))/2$. Dividing by $N$ and applying~\eqref{capacity} proves the first assertion, with $1+2\cdot4\le20$.

\smallskip\noindent
\emph{Choosing a single mark for all rows.}
If $y$ is primal, stop at its first occurrence. If $x$ is primal, start at its last remaining occurrence. Temporarily restore the endpoint spokes at face ends. This is a curve from $x$ to $y$ in $G$, so it meets every track. A restored spoke can meet a track only at its primal end. Thus the trimmed primal walk meets all rows and contains apices only at its ends.

Process the distinct depths $s=\rho(t)$ of the internal rows in increasing order. Among tracks with depth at least $s$, take the first and last in level order. Restrict the current walk to a minimal interval joining these two tracks, in either direction. If there is only one track, take a single visit to it. In the two-track case the open subwalk misses both extreme tracks. It stays between them by separation, and meets every intervening track. The restrictions can therefore be made successively, each inside the preceding one.

A radial path from $x$ to any vertex between these tracks must meet the first track, and a radial path from $y$ must meet the last. Lemma~\ref{tracks} gives $\lambda_G\ge s$ on the restricted walk. Mark any vertex in the final restriction. For each $t$, the restriction at $s=\rho(t)$ contains the mark and a visit to $Q_t$. These subwalks avoid the apices. The two original ends of the trimmed walk give the assertion for apices.
\end{proof}

\subsection{Reaching a common row}

Use the rows of a fixed subdivision throughout. For a strip, restrict each track to its part in the strip. Each guard in the strip has its own distribution from Lemma~\ref{columns}. A statement about a fraction of the marks refers to probability mass, so repeated marks at the same vertex are counted with their total mass.

\begin{lemma}[Common row]\label{reach}
Let $U$ be a set of vertices in a strip. Give each track demand two and each apex demand one. If $|U|<h$, there is a row containing fewer vertices of $U$ than its demand such that, in every guard of the strip, more than $99\%$ of the marks can reach that row within the guard avoiding $U$.

If $|U|<a$, the same conclusion holds with demand one on every row. In this case the chosen row is disjoint from $U$.
\end{lemma}
\begin{proof}
The total demand is $h$ in the first case and $a$ in the second. Since the rows are disjoint, at least one is deficient. Choose a deficient row of maximum depth $s$.

On each deeper row reserve as many vertices of $U$ as its demand. Fix any guard $G$. On a row of depth $j>s$, a reserved vertex in $G$ has $\lambda_G\ge j$. There are at most two rows per depth, each with at most two reserved vertices. Lemma~\ref{columns} bounds the probability that any reserved vertex blocks the chosen subwalk to the deficient row by
\[
  80\eps\sum_{j\ge1}\frac{1}{(1+j)^2}.
\]
The remaining vertices of $U$, including those on no row, are fewer than the total demand at depths at most $s$, hence at most $4(s+1)$. Each blocks mass at most $20\eps/(1+s)^2$, by the choice of subwalk. A deleted apex cannot block such a subwalk, even when the deficient row itself is an apex, since in that case the target apex survives. The sum of the two bounds is less than $0.01$. The choice of row was independent of $G$.
\end{proof}

The two demand functions serve different purposes. With demand two, a deficient track may be broken, but every surviving point on it can still reach at least one of its outer ports. With demand one, all the marks reaching the chosen row lie in a single component meeting both pins. In either case a deficient apex belongs to both pins and survives.

\section{Deleting a sector when the ranks are comparable}\label{reduction}

Label the ports of either side of a lens by their levels, using distinct labels for the two sides. Label the apices individually. For a graph $E$ with the same labelled boundary, $E\oplus H$ denotes the union obtained by identifying equally labelled vertices. We call $E$ the exterior. When we delete an end sector, the ports of the new side inherit the labels of the old side in level order. Deleting an internal sector means identifying corresponding ports on its two sides and keeping the apices. In either case we obtain a minor, by contracting the track segments across the deleted sector and discarding the remaining edges and internal vertices of that sector. The contractions identify the old and new ports at each level, so the same minor relation holds after gluing any exterior. This proves one implication of the next lemma.

\begin{lemma}[Comparable ranks]\label{insert}
Let $T_0$ be a lens of height $h$ with $p\ge1$ subdivided into $26$ sectors, all guards. Suppose the largest sector rank is at most twice the smallest. One can choose a sector from the costs alone such that, if $T_0'$ is obtained by deleting this sector, then for every exterior $E_0$ and every $k\ge\tw(T_0)+2h$,
\[
 \tw(E_0\oplus T_0')\le k\quad\Longleftrightarrow\quad
 \tw(E_0\oplus T_0)\le k .
\]
\end{lemma}

The issue is that the most expensive sector may be at an end of the strip. A bag with enough room to insert a cheaper sector need not have enough room for the whole strip. The proof finds two places in the tree decomposition where the strip contributes many vertices. If a single insertion is too expensive, we retain a prefix of the old decomposition, replay part of it and insert only the cheaper suffix.

For $p=2$ and $c=0$, with every sector a square, the lens is a ladder, and Lemma~\ref{insert} is a weak form of the ladder results of~\cite{ksw,marchand,ladder}: it needs $26$ sectors where four suffice for ladders, and it needs slack. In exchange it allows many tracks, apices and sectors of large treewidth. Removing the part of a strip between two places where a decomposition must cross it is also the idea behind Lagergren's bounds on obstruction sizes~\cite{lagergren}, where the two places are equivalent cuts.

\subsection{Choosing the interval}

Number the sectors from $1$ to $26$. Choose a sector $W_1$ of maximum cost among positions $6,\ldots,21$. Reverse the order if necessary so that at least seven positions of this middle interval follow $W_1$. Take the five sectors preceding $W_1$, $W_1$ itself and the seven sectors following it. This gives a strip $Z$ as in Figure~\ref{fig:cuts}. Use juxtaposition for concatenation and write
\[
  Z=O\,D_0\,A\,B,\qquad
  A=G\,D_1\,P_1\,W_1\,Q_1,\qquad
  B=P_2\,W_2\,Q_2\,D_2\,F\,J_0 .
\]
Here $D_0,D_1,D_2$ are individual sectors providing space between the named parts. They are distinct from the apex set $D$. Delete $J_0$, the last sector of $Z$. Put $B^-=B-J_0$ for the prefix through $F$, and $Y=O\,D_0\,A\,B^-$. Absorb the rest of $T_0$ into the exterior, denoted now by $E$. We must restore $Z$ from a width-$k$ decomposition of $E\oplus Y$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.99cm,y=.84cm,font=\small]
\foreach \i/\lab/\col in {0/O/navy!12,1/D_0/black!3,2/G/navy!12,3/D_1/black!3,4/P_1/navy!12,5/W_1/teal!17,6/Q_1/navy!12,7/P_2/navy!12,8/W_2/teal!17,9/Q_2/navy!12,10/D_2/black!3,11/F/navy!12,12/J_0/rust!15}{
 \draw[fill=\col] (\i,0) rectangle +(1,.92);
 \node at (\i+.5,.46) {$\lab$};}
\foreach \l/\r/\t in {2/7/A,7/13/B}{
 \draw[thick] (\l+.06,1.05)--(\l+.06,1.22)--(\r-.06,1.22)--(\r-.06,1.05);
 \node[above] at ({(\l+\r)/2},1.22) {$\t$};}
\foreach \l/\r/\t in {4/7/I_1,7/10/I_2}{
 \draw[thick] (\l+.06,-.12)--(\l+.06,-.27)--(\r-.06,-.27)--(\r-.06,-.12);
 \node[below] at ({(\l+\r)/2},-.27) {$\t$};}
\node[below] at (0,0) {$L_0$};\node[below] at (2,0) {$L$};
\node[below] at (7,-.32) {$U$};\node[below] at (12,0) {$R'$};
\node[above,rust] at (12.52,1.25) {delete};
\begin{scope}[yshift=-2cm]
\draw[thick] (.35,0)--(12.65,0);
\draw[row] (3.1,0)--(5.3,0) (7.7,0)--(9.9,0);
\foreach \x in {2.1,3.1,4.2,5.3,6.1,6.9,7.7,8.8,9.9,10.9}{\node[primal] at (\x,0) {};}
\foreach \x/\a in {2.6/P_1,5.7/Q_1,7.3/P_2,10.4/Q_2}{\node[above,rust] at (\x,.04) {$e_{\a}$};}
\node[below,teal] at (4.2,-.04) {$u$};\node[below,teal] at (8.8,-.04) {$v$};
\node[left] at (.3,0) {$T$};
\end{scope}
\end{tikzpicture}
\caption{The thirteen sectors of $Z$, with common apices suppressed. Below is the part of the tree between the guard cuts. The coloured segments join the inner endpoints of the two pairs of cuts. The nodes $u,v$ lie between the cuts for their respective pairs.}\label{fig:cuts}
\end{figure}

Let $s_0=\cost(Z)$ and $s_i=\cost(W_i)$ for $i=1,2$. By the choice of $W_1$ all sectors of $B$ have cost at most $s_1$. The hypothesis on the ranks and Lemma~\ref{composition} give
\begin{equation}\label{costineq}
   \cost(B)\le s_1,\qquad s_0-a\le (s_1-a)+(s_2-a),
   \qquad\text{so}\qquad s_0-s_2+a\le s_1 .
\end{equation}
Only this last inequality uses comparability. In particular we allow a strictly decreasing sequence of costs.

Let $L_0$ and $L$ be the ordinary left ports of $Z$ and $A$ respectively, $R'$ the right ports of $Y$, and $U=V(A)\cap V(B^-)$ the common pin of size $a$, including $D$. The right ports of $B$ will be identified with $R'$ when the deleted sector is restored. The role of $F$ is to provide routes to this new right boundary after deletion. The intervening sector $D_2$ separates these routes from $P_2 W_2 Q_2$ except at the apices.

\subsection{Two places to insert a decomposition}\label{peaks}

Fix a decomposition $(T,\beta)$ of $E\oplus Y$ of width at most $k$. By duplicating bags assume $T$ has maximum degree three. A linkage of size $b$ consists of $b$ paths, vertex-disjoint including their ends, with paths of length zero allowed. When linking to a bag or a set of bags in a specified subgraph, only vertices of that subgraph are eligible targets.

\paragraph{Small mass in a bag.}
Put $S_0=L_0\cup R'\cup D$. If $Y$ has a linkage of size $h$ from $S_0$ to some bag, enlarge the branch sets of the terminals along these paths and project onto $E$. This puts $S_0$ in one bag. Attach there an optimal decomposition of $Z$ with $S_0$ added throughout. This gives width at most $k$. This is the width-$k$ form of the labelled-minor criterion of Bodlaender and Koster for safe separators~\cite{bk06}, and of the corresponding case in the ladder proofs of Chaplick et al.~\cite{ladder}.

Assume henceforth that no such bag exists. For a tree edge $e=bb'$, its adhesion is $X_e=\beta(b)\cap\beta(b')$. A connected subgraph disjoint from $X_e$ has all its occurrences on one side of $e$. For a bag or an adhesion $X$, Menger's theorem gives a set $V_X$ of fewer than $h$ vertices separating $S_0$ from $X\cap V(Y)$ in $Y$, allowing deletion of endpoints. Apply Lemma~\ref{reach} with track demand two. Every surviving point of the deficient row reaches $S_0$ in $Y-V_X$. Hence in each guard more than $99\%$ of the marks reach $S_0$ avoiding $V_X$. None of these marks belongs to $X$. Thus $X$ contains less than $1\%$ of each guard's mass.

\paragraph{Four ordered cuts.}
For each of $P_1,Q_1,P_2,Q_2$ separately, assign each mark to a bag containing it. Take a weighted centroid of $T$, so every branch there has mass at most $1/2$. This is the usual argument giving balanced separators from tree decompositions~\cite{rs2,reed}. Such a node can be found by walking into a branch of mass more than $1/2$ as long as one exists. The node has mass below $0.01$ and there are at most three branches. Some branch therefore has mass at least $0.99/3$. Its incident edge splits the assigned mass with at least this much on each side. Removing the mass of its adhesion leaves more than $0.20$ on each side whose vertices occur \emph{exclusively} there. For guard $K$ denote the chosen edge by $e_K$.

Apply the preceding separator argument to $X_{e_K}$. Every component of $Y-V_{X_{e_K}}$ meeting $S_0$ misses the adhesion and thus occurs on just one side of $e_K$. Among the marks of $K$ reaching the deficient row there are exclusive marks from both sides. The row must therefore be a track with one vertex deleted, strictly between two points reached in the segment of that track in $K$. Its two remaining portions occur on opposite tree sides. Since the same row works in all guards, more than $99\%$ of the mass of each guard preceding $K$ occurs exclusively on one side, and more than $99\%$ of each guard following $K$ on the other.

Orient each cut from the side containing most of $O$ to the side containing most of $F$. A bag assigned a mark of $O$ can be chosen on the first side of all four cuts, by the union bound. Similarly choose one for $F$ on the last side of all four. The four edges lie on the path between these nodes. They are distinct and in the geometric order, since for two guards $K$ before $K'$ the edge $e_{K'}$ must lie strictly on the $F$ side of $e_K$ to split $K'$ as required.

\paragraph{The two large contributions.}
Let $I_i=P_i W_i Q_i$. Inside $P_i$ link the left pin of $W_i$ to $X_{e_{P_i}}$ by $a$ disjoint paths. Otherwise fewer than $a$ vertices separate them there. By Lemma~\ref{reach} with demand one, a surviving component meeting that pin contains more than $99\%$ of the marks of $P_i$. This contradicts the exclusive masses on both sides of the adhesion. Link the right pin through $Q_i$ similarly. Extend the port branch sets of $W_i$ along the paths, uniting the two paths starting at each common apex. The branch sets are disjoint, since each linkage uses every vertex of its starting pin and $P_i,Q_i$ meet only in $D$. All other vertices of $W_i$ have singleton branch sets.

Projection onto $W_i$ now gives a marked path joining the inner endpoints of the edges $e_{P_i},e_{Q_i}$. It follows that there are distinct nodes $u,v$ on the first and second of these paths, respectively, in that order, with
\begin{equation}\label{peakeq}
  |\beta(u)\cap V(I_1)|\ge s_1,\qquad
  |\beta(v)\cap V(I_2)|\ge s_2 .
\end{equation}

\subsection{How to reattach the exterior}\label{splice}

For $x$ on the tree path $[u,v]$, call the branch of $T-x$ towards $e_{Q_2}$ the right branch and all other branches left branches. For $x\ne v$ the right branch is the one towards $v$. We shall use either the whole interval $Y$ or its suffix $AB^-$, including the omitted prefix $O D_0$ in the exterior in the latter case. Denote the current left ports by $M$ (either $L_0$ or $L$), the current exterior by $E_M$, and the current boundary by $S_M=M\cup R'\cup D$. Define
\begin{align*}
 M_x&=\{\ell\in M:\ell\in\beta(x)\text{ or }\ell\text{ occurs in the right branch}\},\\
 R_x&=\{z\in R':z\in\beta(x)\text{ or }z\text{ occurs in a left branch}\},\\
 X_M(x)&=\beta(x)\cap(V(E_M)\setminus S_M).
\end{align*}
We write $L_x$ for $M_x$ when $M=L$, and $(L_0)_x$ when $M=L_0$.

\paragraph{Short linkages.}
Inside the first guard ($O$ or $G$), link the full left pin to the vertices in $\beta(x)$ or occurring in left branches. Indeed, any set of size less than $a$ leaves more than $99\%$ of the marks of this guard connected to the pin by Lemma~\ref{reach}. More than $99\%$ of its marks occur exclusively on the far left of $e_{P_1}$, in left branches. Thus Menger's theorem gives the linkage. Each path starting in $M_x$ meets $\beta(x)$, since the nodes meeting a connected subgraph form a subtree. Truncate these paths at the first such vertex and discard the others. They avoid $D$ since every apex was a source. Obtain the analogous linkage from $R_x$ to $\beta(x)$ in $F-D$.

\paragraph{Full linkages.}
The entire left pin can be linked to $\beta(x)$ through the strip from its first guard through $Q_2$. Fewer than $a$ deletions leave a common intact row connecting that pin to more than $99\%$ of each of the marks of $P_1,Q_2$. Among these are a mark exclusive to the far left of $e_{P_1}$ and one exclusive to the far right of $e_{Q_2}$. The surviving component must meet $\beta(x)$, proving the assertion. This linkage misses $R'$ and the short linkage in $F-D$. Likewise the full right pin links to $\beta(x)$ through the strip from $P_1$ through $F$, disjoint from the short linkage on the left. The two full linkages may intersect each other.

\begin{lemma}[Direct insertion]\label{direct}
Let $C$ denote $Z$ if $M=L_0$, and $AB$ if $M=L$. If
\begin{equation}\label{directcost}
 |X_M(x)|+|M_x|+|R_x|+\cost(C)\le k+1,
\end{equation}
then $\tw(E\oplus Z)\le k$.
\end{lemma}
\begin{proof}
The construction follows the insertion step of Chaplick et al.\ for ladders~\cite[Section~6]{ladder}, who insert a path of new bags at a bag cutting across the ladder. Replace $x$ by a marked decomposition of $C$ from Lemma~\ref{composition}, carrying $X_M(x)\cup M_x\cup R_x$ on its marked path. Attach the left branches at the first node, and the right branch at the last. Keep the exterior in the old bags. In the left branches project the full left linkage and the short right linkage onto their respective starting vertices. In the right branch use the full right and short left linkages. Discard all other vertices of the old strip outside its boundary. The two linkages used together are disjoint and meet no other terminals, so no old bag grows.

In the left branches the projected sources are precisely $M\cup D\cup R_x$. For each such source the nodes meeting its path formed a subtree containing $x$. Thus in each branch where the source now occurs it reaches the attachment node, and it belongs to the new first bag. The same holds on the right. Apices and ports needed on both sides persist along the new path. Other exterior vertices needing to cross the cut are in $X_M(x)$. Every exterior edge formerly covered at $x$ is covered since both its endpoints are carried. This proves the tree decomposition axioms. The marked bags fit by~\eqref{directcost} and the others by the assumed slack.
\end{proof}

\subsection{Replaying part of the decomposition}\label{replay}

The following notation refers to the strip in Figure~\ref{fig:cuts}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}l@{\qquad}p{.78\linewidth}@{}}
\hline
$T_0$ & Original lens of $26$ sectors.\\
$Z$ & Strip of $13$ sectors whose last sector $J_0$ must be restored.\\
$A$ & Part of $Z$ covered by replaying the projected decomposition.\\
$B$ & Suffix of $Z$ including $J_0$, covered by a new marked decomposition.\\
$U$ & Common pin of $A$ and $B$, present in the last copied bag.\\
$I_1,I_2$ & Strips $P_i W_i Q_i$ contributing at least $s_1$ vertices to $\beta(u)$ and $s_2$ to $\beta(v)$, respectively.\\
\hline
\end{tabular}
\end{center}

We finish the proof of Lemma~\ref{insert}. First try to insert $Z$ at $v$. If
\begin{equation}\label{largeA}
   |\beta(v)\cap(V(A)\setminus U)|+s_2\ge s_0,
\end{equation}
we are done. Indeed, the first term counts vertices disjoint from $I_2$, which contributes at least $s_2$ by~\eqref{peakeq}. The short linkages in $O-D$ and $F-D$ give at least $|(L_0)_v|+|R_v|$ other vertices in the bag, disjoint also from $X_{L_0}(v)$. These disjoint sets give
\[
  |\beta(v)|\ \ge\
    |X_{L_0}(v)|+
    \bigl(|(L_0)_v|+|R_v|\bigr)+
    |\beta(v)\cap(V(A)\setminus U)|+s_2 .
\]
Here $D_0$ ensures that the short left linkage in $O-D$ misses $A$. This proves~\eqref{directcost} for $M=L_0$.

Suppose then that~\eqref{largeA} fails. Link $U$ to $\beta(v)$ in $I_2$. This uses the same argument as for the full linkages. An intact row after fewer than $a$ deletions joins $U$ to marks exclusive to the outer sides of $e_{P_2}$ and $e_{Q_2}$, so its component meets $\beta(v)$. Extend the branch sets of $U$ along the linkage and project onto $A$. Denote the projected bags by $\alpha(x)$ for $x\in V(T)$. All vertices of $A$ outside $U$ have singleton branch sets. We have $U\subseteq\alpha(v)$ and
\begin{equation}\label{low}
 |\alpha(v)|=a+|\beta(v)\cap(V(A)\setminus U)|<a+s_0-s_2\le s_1
\end{equation}
by~\eqref{costineq}. Thus the contribution of $A$ has fallen below the cost of $W_1$ by the time the path reaches $v$.

\paragraph{Choosing where to start.}
From now on take $M=L$. The entire prefix $O D_0$ is now part of $E_L$ and will be kept with the exterior. In particular we need no new marked decomposition of that prefix. As $x$ goes from $u$ to $v$ the sets $L_x$ decrease by inclusion. Choose $t$ on $[u,v]$ maximising
\[
 b(x)=|\alpha(x)|-|L_x|.
\]
At $u$ the projection retains all vertices of $\beta(u)$ in $I_1$. It also retains at least $|L_u|$ further vertices by the short linkage in $G-D$, disjoint from $I_1$ because of $D_1$. Thus $b(t)\ge b(u)\ge s_1$ by~\eqref{peakeq}. Set $Q=X_L(t)\cup R_t$. Since the branch sets for $A$ lie in $A\cup I_2$, they miss $X_L(t)$ and the short linkage in $F-D$. Consequently
\begin{equation}\label{budget}
 |\alpha(t)|+|Q|\le k+1,\qquad
 |\alpha(x)|+|L_t\setminus L_x|\le|\alpha(t)|\quad (x\in[t,v]).
\end{equation}
The second inequality is just $b(x)\le b(t)$. If $b(t)\ge s_0$, use Lemma~\ref{direct} at $t$, since $\cost(AB)\le s_0$. Otherwise $t\ne v$, since $b(v)\le|\alpha(v)|<s_1\le b(t)$ by~\eqref{low}, and
\begin{equation}\label{smallbag}
     |\alpha(t)|<s_0+|L_t|\le h+p\le 2h .
\end{equation}

\paragraph{The new path.}
The construction below uses part of the old tree twice: a copy of $[t,v]$ carries the projection onto $A$, while the old right branch is kept for the exterior. Korhonen's split operation~\cite{korhonen} likewise builds one copy of a decomposition for each side of a separation, intersecting the bags with that side, and joins the copies at a new bag. He credits the idea to the proof of Bellenbaum and Diestel~\cite{bd} of Thomas's theorem on linked decompositions~\cite{thomas}. What is new here is that only a path of the old tree is copied, and its bags are padded with the left ports that would otherwise be disconnected.

Cut $T$ at $t$. Make a copy of $[t,v]$, followed by the marked path of a decomposition of $B$ as in Lemma~\ref{composition}. On the copy use bags $C_x\cup Q$, where
\[
 C_x=\alpha(x)\cup(L_t\setminus L_x)\quad(t\le x<v),\qquad
 C_v=\alpha(v)\cup L_t .
\]
Here the inequalities on nodes refer to the order along the path. On the marked path of $B$ add $L_t\cup Q$ to every bag. The two paths are joined by an edge between bags containing $U\cup L_t\cup Q$. By~\eqref{budget}, $|C_x|\le|\alpha(t)|$ for $x<v$, and this also holds at $v$ by~\eqref{low} and $s_1\le b(t)$. The marked bags of $B$ fit because $\cost(B)\le s_1\le b(t)$. The bags off its marked path fit by Lemma~\ref{composition}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.02cm,y=.82cm,font=\small]
\draw[thick] (0,0)--(2,0) (0,0)--(0,1.05) (0,0)--(0,-1.05);
\draw[row] (2,0)--(6,0);
\draw[thick] (6,0)--(7,0);
\draw[navy,very thick] (7,0)--(10,0);
\draw[thick] (10,0)--(12,0) (12,0)--(12,1.05) (12,0)--(12,-1.05);
\foreach \x in {3.3,4.7,6}{
 \draw[teal] (\x,0)--(\x,.66);
 \draw[teal,fill=teal!9] (\x,.66)--(\x-.45,1.45)--(\x+.45,1.45)--cycle;}
\foreach \x in {0,2,3.3,4.7,6,7,8,9,10,12}{\node[primal] at (\x,0) {};}
\node[above,align=center] at (.96,.16) {left\\branches};
\node[above,align=center] at (11.18,.16) {right\\branch};
\node[below] at (2,0) {$t$}; \node[below] at (6,0) {$v$};
\node[above,navy] at (8.5,.14) {marked path of $B$};
\node[above,teal] at (4.65,1.5) {rebuilt branches of $A$};
\node[below,teal] at (4,-.14) {$C_x\cup Q$};
\draw[rust,thick] (2,-.81)--(2,-.95)--(10,-.95)--(10,-.81);
\node[below,rust] at (6,-.95) {carry $Q$ throughout};
\end{tikzpicture}
\caption{The new decomposition. The old right branch is retained for the exterior. The green path is a separate copy used for $A$. At its last node the whole pin $U$ is available for attaching $B$.}\label{fig:replay}
\end{figure}

\paragraph{Branches of the copy.}
For each $x\in(t,v]$ consider each branch off $[t,v]$ at $x$, including any continuation beyond $v$. Let $W$ be the union of its $\alpha$-bags. Hang at the copy of $x$ an optimal decomposition of $A[W]$ with $C_x$ added to all its bags. Empty branches may be omitted. By~\eqref{smallbag} the new bags have size at most
\[
   \tw(A[W])+1+|C_x|\le \tw(T_0)+1+2h\le k+1 .
\]
Only $C_x$ needs to be added in these branches. We carry the exterior set $Q$ along the path.

\paragraph{Old branches at the cut.}
Attach the old left branches at the copy of $t$ and the old right branch at the last marked node of $B$. Retain the vertices of $E_L$ in their old bags. In addition do the following, discarding the rest of the old strip.
\begin{itemize}
\item In the left branches keep the projected bags $\alpha$ and project the short linkage for $R_t$ onto its sources.
\item In the right branch project the full right linkage and the short linkage for $L_t$ onto their sources.
\end{itemize}
No old bag grows. In the first case the only overlap of the model of $A$ with $E_L$ is at the corresponding terminals $L\cup D$, and the short paths in $F-D$ are disjoint from the model. In the second case the two linkages are disjoint, as in Lemma~\ref{direct}.

\paragraph{Verification.}
First consider $A$ alone. The projected decomposition is retained in the left branches, copied on $[t,v]$, and replaced in all other branches by decompositions covering their old vertices and edges. A vertex occurring in such a branch and elsewhere already belonged to its attachment bag in $\alpha$. Thus it remains connected. We need some care for the extra occurrences of $\ell\in L_t$. Its branch set in the projection is a singleton. On the copy we add it on a suffix ending at $v$. If it has an earlier occurrence on the path, there is no gap before this suffix. Indeed, at any intervening $x$ with $\ell\in L_x$, it occurs at $x$ or further to the right, and connectedness forces it into $\alpha(x)$. The same argument applies to an occurrence in a left branch at $t$.

There is one more possibility. All old occurrences of $\ell$ may lie in a branch off the copied path at some $x>t$. Then $\ell\notin L_x$ if $x<v$, so $\ell\in C_x$ in all cases. Adding $C_x$ throughout the rebuilt branch joins its occurrences to the copy. The bound $|C_x|\le 2h$ is what allows us to make this connection even if the old occurrence was far from the root of the branch.

The vertices of $U$ reach the last copied bag and the first marked bag of $B$. All apices persist along the marked path of $B$. On the exterior side, $L_t$ reaches the right branch via $C_v$ and the marked path of $B$. Ports in $L\setminus L_t$ occur only on the left in the original decomposition. The projected sources in the right branch reach its attachment whenever present, since their linkage paths meet $\beta(t)$. The same holds for $R_t$ in the left branches, and $R_t$ is carried all the way to the right pin. The remaining right ports occur only on the right. Every other exterior vertex needed on both sides lies in $X_L(t)$. Finally $C_t\cup Q$ contains every exterior vertex of $\beta(t)$, preserving the exterior edges covered there. This proves Lemma~\ref{insert}.\qed

\subsection{Finding and applying the rule}

For integers $q\ge4r$ and $r\ge2$ call a lens \emph{small} if it contains at most $q$ primal vertices, counting its boundary. A triconnected plane graph is \emph{reduced} if it contains no small lens $Z$ of height at most $r$ with the subdivision of Lemma~\ref{insert}. Each sector in this definition may itself have many further subdivisions.

\begin{lemma}\label{normalise}
Under the assumptions of Proposition~\ref{preprocess}, in time $n^{O(r)}$ we can produce $O(n)$ reduced triconnected plane graphs, each on at most $n$ vertices, whose simultaneous width-$k$ test is equivalent to the original test.
\end{lemma}
\begin{proof}
Split at separators of size zero, one or two, in increasing order of size. These separators are safe for treewidth by Bodlaender and Koster~\cite{bk06}, and Grigoriev et al.\ use the same reduction to triconnected planar graphs~\cite{gktz}. The triconnected components can be found by the algorithm of Hopcroft and Tarjan~\cite{ht}. For completeness we sketch the argument. For a two-vertex separator in a biconnected graph complete the separator to an edge in both children. Each child is a planar minor, using a path through the other side for the new edge. Such a path exists since each component off the separator has both vertices as neighbours. Decompositions of the children glue at bags containing the common clique. The same argument applies to separators of size at most one. Pieces of order at most three can be discarded since $k\ge2$.

In each triconnected piece enumerate all families of $27$ internally disjoint radial paths of the same length at most $r$ with common ends, testing their order and the choice of outer disk. There are $n^{O(r)}$ choices. Check that the disk is a small lens with $p\ge1$. For each such lens test the $26$ guard conditions by flow and compute the sector costs by Lemma~\ref{compute}. If all the sectors are guards and the largest rank is at most twice the smallest, delete the sector chosen in Lemma~\ref{insert}. This is safe by Lemma~\ref{insert}, since $\tw(Z)+2h\le\zeta\sqrt q+2r\le k$. Use the minor described there, suppress loops and parallel edges, and restart on the changed piece, splitting again if necessary.

Each deletion removes at least $p\ge1$ primal vertices. The sum of $\max\{|V|-3,0\}$ over the current pieces decreases at every deletion or binary split of a piece of order at least four. Thus there are $O(n)$ operations. At termination all remaining pieces are reduced.
\end{proof}

\section{The cost of a detour}\label{detour}
The maximum rule of Lemma~\ref{composition} compares lenses with the same ends. When counting paths we shall also encounter a lens whose ends are two intermediate nodes of a route through a larger lens. The sizes of the pins can now differ. Subtracting these sizes from the costs gives the following inequality. The constant 40 is convenient and has not been optimised.

\begin{lemma}[Detour bound]\label{rank}
Let $H$ have ends $x,y$ and height $h$. Inside its closed disk let $K$ be a lens with ends $u,v$ and height $h'$. Suppose that there are radial walks in $H$ from $x$ to $u$ and from $v$ to $y$ of lengths $\alpha,\beta$. Then
\[
  \Delta=\alpha+h'+\beta-h\ge0,\qquad
  \rk(K)\le \rk(H)+40\Delta .
\]
The walks may run through $K$ and may intersect each other. The two disks may share boundary arcs.
\end{lemma}
\begin{proof}
Concatenate the access walks with either side of $K$. The result is a walk of length $h+\Delta$ from $x$ to $y$ in $H$, so $\Delta\ge0$. Use primes for the parameters of $K$. Construct the rows of $H$. Each is connected between the two outer pins, hence meets every bag on the marked path of any marked decomposition. A row meeting $K$ must meet its boundary, since its ends are on the boundary of $H$ and it cannot cross a radial edge. Contacts are at primal vertices. Write $m$ for the number of such rows. In the projections below every branch set will avoid the $a-m$ rows disjoint from $K$. Thus we can subtract at least $a-m$ from the size of every marked bag before adding any vertices.

\paragraph{Extending ports.}
Consider internal primal levels $t$ strictly between $\alpha$ and $h-\beta$. The approach walks miss their tracks by the row distance bounds. Thus $u$ and $v$ are on opposite sides of each such track and both sides of $K$ meet it at internal ports. Call a track good if it meets each side just once. Its part from the outer left port to the first contact and its part from the last contact to the outer right port lie outside the open disk of $K$. These are disjoint extensions of the two ports to the outside pins, consistently oriented for all good tracks.

To check orientation, orient each track from the left to the right of $H$. The component towards $x$ is always on the same local side of this oriented arc. Each $u$--$v$ side crosses once from that component to the other. The interior of $K$ lies on opposite local sides of the two oriented $u$--$v$ arcs. Thus the track enters on the same named side of $K$ for every good track. Contacts on a shared boundary can equally be read by extending the track ends a little outside $H$ and using small vertex neighbourhoods. Indeed, at the unique contact the two subarcs of the $u$--$v$ side lie in different components of the complement of the track. We may interchange the two named sides of $K$ if necessary, since reversing the marked path has no effect on cost.

\paragraph{No detour.}
When $\Delta=0$, both concatenations are geodesics. Each internal primal port of $K$ lies on the unique row of its level, since the concatenation meets that row and has exactly one vertex at that level. All $p'$ corresponding tracks are good. Each primal endpoint of $K$ lies on its own row, which can be contracted in full onto it. That row has no other contact with $K$. Indeed, every other contact would also be a boundary vertex of $K$ on one of the two geodesics at that same level. Thus $m=a'$ and all pins extend. Project an optimal marked decomposition of $H$ onto $K$ using these extensions. Each marked bag loses at least $a-a'$ vertices, proving the bound.

\paragraph{Positive detour.}
Suppose $\Delta\ge1$. There are at least $p'-\Delta$ levels under consideration, by shortening the level interval $(\alpha,\alpha+h')$ by $\Delta$ at its far end. Here the parity of primal levels agrees under the shift by $\alpha$, because the radial graph is bipartite. On either side there are only $p'$ internal ports, so at most $2\Delta$ of these tracks can have extra contacts. With $g$ good tracks, $p'-g\le3\Delta$. In particular $m\le 2p'+c'-g$, by counting boundary vertices and using both contacts of each good track. Extend only the good ports and keep the remaining vertices of $K$ as singletons. After projection put every unmatched boundary vertex in every bag, including off-path bags.

The resulting cost is at most $\cost(H)-(a-m)+(2p'+c'-2g)$. Subtracting $a'$ shows
\[
  \rk(K)-\rk(H)\le (m-a')+2(p'-g)+c'
   \le 9\Delta+2\le40\Delta .
\]
\end{proof}

\section{Counting paths in a reduced graph}\label{count}

Fix $q\ge4r$, $r\ge2$ and a reduced triconnected plane graph $J$ on at most $n$ vertices. We prove~\eqref{target}. The overall plan, to reduce the region between consecutive internally disjoint paths and then bound the paths in a reduced graph, is the one used by Bartier, Bousquet and Mouawad for token sliding~\cite{bbm}. The recursion on excess refines the one in the previous version~\cite{previous}. Two features of the proof are worth pointing out. First, the reduction allows a factor of two between ranks. Thus if a sector is too cheap for the reduction, a fixed power of the rank suffices to account for the paths in that sector. Second, we shall split a path at its \emph{first} internal encounter with a selected geodesic. The prefix then avoids all the selected geodesics, whereas the suffix need not avoid any of them. This asymmetry keeps the obstacles in the recursion connected.

\subsection{Two kinds of path counts}

For distinct radial nodes $x,y$ we count simple $x$--$y$ paths of length exactly $\ell$, where $1\le\ell\le r$. The \emph{open arc} of a path is its drawing with the two endpoints removed.

\paragraph{The lens count.}
In a small lens $H$ with ends $x,y$, height $d\le\ell$ and $p\ge1$, count the paths with open arc in its open disk. Put $e=\ell-d$ and $W=\rk(H)$. The distance $d$ here is measured in the \emph{closed} disk, even if neither side is among the paths being counted.

\paragraph{The general count.}
On the sphere we allow an obstacle $O$, either empty or a connected subgraph of $R$ with at least one edge. If it is nonempty at least one endpoint must lie on $O$. At each endpoint on $O$, prescribe one \emph{corner}, an open interval in the rotation between two consecutive incident edges of $O$. At a vertex of degree one in $O$ this is the full rotation cut at its unique incident edge of $O$. A path is admissible if its open arc misses $O$ and its first and last spokes respect any prescribed corners.

We may also specify an ambient lens $H$ of height $h$ with ends $X,Y$. Then $O$ must contain its boundary cycle, and we require both endpoints and the path to lie in the closed disk $H$. We are given radial walks in $H$ from $X$ to $x$ and from $y$ to $Y$ of lengths $\alpha,\beta$, respectively. These walks may intersect $O$.

Write $d$ for the least length of an admissible path, and call such a shortest path an admissible geodesic. We may assume a path of length $\ell$ exists. Set $e=\ell-d$, called the \emph{excess}, and put
\[
  W=\min\{\ell,\rk(H)+40(\alpha+d+\beta-h)\}
\]
when $H$ is specified, and $W=\ell$ otherwise. We can reverse the order of the endpoints, reversing the access walks and interchanging $X,Y$ as well. If a lens $K$ of height $d$ with ends $x,y$ lies in $H$, then $\rk(K)\le W$ by Lemma~\ref{rank} and $\rk(K)\le d$. Without an ambient lens the latter bound alone suffices.

\begin{proposition}\label{simul}
There is an absolute constant $M$ such that, with
\begin{equation}\label{potential}
 A=2+n/q,\qquad P=M A^6,\qquad
 f(\ell,e,W)=\frac{P^{\ell-1+e}(1+W)^{32}}{\ell^{38}},
\end{equation}
the lens count is at most $f(\ell,e,W)$ and the general count is at most $100A f(\ell,e,W)$.
\end{proposition}

The proof is by induction on $\ell$, and for each $\ell$ on $e$, both in increasing order. At a given pair $(\ell,e)$ we first prove the lens count in order of increasing rank and then the general count. For $\ell=1$ the result holds because the radial graph is simple. We use $1+W$ so that rank zero is allowed. The factor $P^{\ell-1+e}$ loses a factor of $P$ at every split, even when the excesses of the two parts sum to the original excess. The difference $38-32=6$ gives a summable bound for splits close to the ends.

The choice $P=MA^6$ leaves room for the choices at a split. The two general counts contribute a factor $(100A)^2$. Choosing a selected geodesic and a corner at the starting node costs another factor $O(A^2)$ in Section~\ref{firsthit}. Thus four powers of $A$ suffice for these factors. We allow two more for slack and choose $M$ to absorb the absolute constants in~\eqref{constants}.

\subsection{The cost of a split}\label{split}

Write $f=f(\ell,e,W)$ for the current bound without its prefactor. When additional restrictions raise the distance by $s\ge1$ at the same length, use the same ambient lens and access walks. For a lens count use the lens itself, with access walks of length zero. The new parameter is at most $W+40s$. Consequently
\begin{equation}\label{rise}
 \frac{f(\ell,e-s,W_{\rm new})}{f}\le
 \left(\frac{41^{32}}P\right)^s ,
\end{equation}
since $1+W+40s\le(1+W)41^s$. An empty class contributes zero.

Now split at an internal node $z$ in position $i$. Use general counts for both pieces with lengths $\ell_1=i$ and $\ell_2=\ell-i$. Keep all old restrictions on their respective endpoints. For a lens count take its boundary cycle as obstacle, with the inward corners, and its own disk as ambient lens. Either piece may be further restricted. Suppose that any two admissible pieces concatenate to a walk in the old domain which, after removing loops, gives an admissible path there. For the lens count it suffices that the walk stays in the closed lens. With $d_1,d_2$ the two new distances, we have
\[
 \delta=d_1+d_2-d\ge0,\qquad e_1+e_2=e-\delta .
\]
Use the old ambient lens if present. For the prefix extend the access walk at the far end by a shortest admissible suffix, and conversely for the suffix. This gives
\[
 W_i\le\min\{\ell_i,W+40\delta\}\qquad(i=1,2).
\]
Indeed the uncapped expression for the rank increases by $40\delta$, and if the old cap was active then $\ell_i\le\ell=W$. Without an ambient lens this is immediate.

Let $j=\min\{\ell_1,\ell_2\}$. For the shorter child use $1+W_i\le2j$, and for the longer use $1+W_i\le(1+W)41^\delta$. Since $\ell/(\ell_1\ell_2)\le2/j$, we get
\begin{equation}\label{splitratio}
 \frac{f(\ell_1,e_1,W_1)f(\ell_2,e_2,W_2)}{f}
 \le \frac{2^{70}}{Pj^6}\left(\frac{41^{32}}P\right)^\delta .
\end{equation}
A prescribed single edge may also serve as one piece, using $d_i=\ell_i=1$ and $W_i=0$. Its count is one, and that edge supplies the corresponding access walk.

Fix $\eta=10^{-14}$. Choose $M$ so large that for all $A\ge2$
\begin{equation}\label{constants}
 100 A\frac{41^{32}}P\le\eta,\qquad
 10^5 A^2(100A)^2\frac{2^{70}}P\le\eta .
\end{equation}
These inequalities are possible by~\eqref{potential}. In particular, by the shorter-length induction hypothesis the number of paths for one fixed split, including any fixed choices of corners in the children, is at most
\begin{equation}\label{fixedsplit}
 \frac{\eta f}{10^5 A^2 j^6}.
\end{equation}
We will use the weaker bound $\eta f/j^6$ when counting in a lens.

\paragraph{Hits on a geodesic.}
Say that a path \emph{hits} a geodesic between the same ends if they share an internal node. If the hit is at position $i$ on the path and position $t$ on the geodesic, then
\[
  1\le t\le i,\qquad 1\le d-t\le\ell-i .
\]
Indeed one can combine the prefix of one path with the suffix of the other and erase loops. In the general count the geodesic is admissible, so this preserves the endpoint conditions. In a lens both routes are in the closed disk. Thus for fixed $i$ there are at most $j$ possible hit nodes on a specified geodesic. In a lens, for each fixed internal $z$ of the open disk the two pieces use the original boundary as obstacle, with $z$ unrestricted. Their old endpoints are on the obstacle. We obtain the following two bounds in the lens count.
\begin{itemize}
\item At a specified position $i$, at most $\eta f/j^6$ paths pass through a specified node $z$.
\item At most $10\eta f$ paths hit a specified geodesic, since there are at most two positions for each $j$ and $2\sum_{j\ge1}j^{-5}<10$.
\end{itemize}
In the general count a split may leave one piece without an endpoint on the old obstacle. We handle this in Section~\ref{firsthit}.

\section{Proof of the path bound}\label{induction}

\subsection{Many paths in a small lens}\label{smallcount}

We prove the lens count of Proposition~\ref{simul} at $(\ell,e,W)$. Suppose a small lens $H$ of height $d=\ell-e$, with $p\ge1$ and $\rk(H)=W$, has more than $f$ paths of length $\ell$ with open arc in its interior. Take an inclusion-maximal family of internally disjoint geodesics in the closed disk including both sides. Order them from left to right.

\paragraph{Finding twenty-six sectors.}
In an open gap between successive members the distance increases by at least one, if there is any path at all. A geodesic in the open gap could otherwise be added to the family. For the general count take the union of the family as obstacle, with the two corners pointing into the gap, and $H$ as ambient lens. By induction on excess and~\eqref{rise}--\eqref{constants}, at most $\eta f$ paths have open arc in that gap. This number is zero if $e=0$.

At each member record the number of counted paths starting strictly to its left, in the order of spokes at $x$ inside the disk. The first value is zero and the last exceeds $f$. An increment is at most $21\eta f$. Indeed, a path starting between two members either stays in the open gap or hits a bounding member. A tie on the first spoke is also a hit, since $d\ge2$. Apply the two hit bounds of Section~\ref{split}.

For each $i=1,\ldots,27$ select the first member at which the recorded count reaches $if/28$. The overshoot is at most $21\eta f$, so these members are distinct. In each of the $26$ sectors between consecutive selected members there are more than
\[
  (1/28-21\eta-20\eta) f > f/32
\]
paths with open arc in its interior. To see this, take the difference of the recorded values and discard paths hitting either of the two delimiting members. Every remaining path stays in that sector by separation.

\paragraph{Each sector is a guard.}
In such a sector $G$ give equal probability to its open paths of length $\ell$. For any internal node $z$ visited by one of these paths, the nearer end along the path is at least $\lambda_G(z)$ steps away. The bound for a specified node at a specified position gives load at most
\[
  \frac{32}{f}\sum_{j\ge\lambda_G(z)}\frac{2\eta f}{j^6}
  \le \frac{\eps}{(1+\lambda_G(z))^2},
\]
using $\sum_{j\ge u}j^{-6}\le 2u^{-5}$ for integers $u\ge1$. This verifies~\eqref{capacity}.

\paragraph{Comparing ranks.}
All the sectors have rank at most $W$ by Lemma~\ref{composition}. If $W=0$ they all have rank zero. Otherwise a sector of rank $W'\le W/2$ would have, by the induction on rank, at most
\[
    \left(\frac{1+W'}{1+W}\right)^{32} f
    \le (3/4)^{32} f < f/32
\]
open paths of length $\ell$, since $W$ is a positive integer. Thus in either case the largest rank is at most twice the smallest. The strip spanned by the $27$ members is small and satisfies Lemma~\ref{insert}, contradicting reducedness. This proves the lens count.

\subsection{Choosing a bounded number of geodesics}\label{grouping}

We turn to the general count at $(\ell,e)$, with $\ell>1$. If $O$ is nonempty orient the paths so that $y\in O$. Fix an inclusion-maximal family $\mathcal F$ of internally disjoint admissible geodesics. If there are at least two members, order them by their spokes in the corner at $y$, or break the cyclic order arbitrarily if $O$ is empty. Call the gap from the last member back to the first the outer gap.

\paragraph{Where can the obstacle lie?}
Every gap other than the outer gap has open disk disjoint from $O$. Indeed, at $y$ all incident edges of $O$ lie in the outer gap. If $x\notin O$, connectedness and disjointness from the open arcs of the family suffice. If $x\in O$, a simple $y$--$x$ path in $O$ reaches $x$ through the outer gap. Since all family spokes at $x$ lie in a single prescribed corner, all edges of $O$ there also lie in this gap. Every component of $O-\{x,y\}$ attaches at one of the two ends, which proves the assertion.

Consequently any nonempty interval of successive gaps excluding the outer one gives a lens of height $d$. Its closed disk lies in the ambient lens if present, since the ambient boundary belongs to $O$ and the open arcs of the family lie inside that boundary. A shorter path within this disk would be admissible. In particular at either endpoint on $O$ the whole interval of spokes in the disk respects the prescribed corner.

\paragraph{Grouping gaps.}
Keep the outer gap as a single exceptional gap. Among the remaining gaps also make exceptional those with more than $q/2$ primal vertices in their interiors. There are at most $2n/q$ of these. In the special case $p=0$ make all gaps exceptional. Indeed, either $d=1$ and there is only one member, or $d=2$ and the two primal ends have at most two common faces in a triconnected plane graph~\cite[proof of Proposition~6]{gktz}.

Assume $p\ge1$. The following grouping into small pieces is in the spirit of Frederickson's $r$-divisions of planar graphs~\cite{frederickson}, but the pieces are formed greedily along the cyclic sequence of geodesics. Charge to each nonexceptional gap the primal vertices of its open disk and the $p$ ports on the member starting it. These weights sum to at most $n$, and each is at most $q/2+r\le q-r$. In each run of nonexceptional gaps greedily form consecutive blocks of weight at most $q-r$, making each as long as possible. Each block gives a small lens, since the final side and the apices add at most $r$ primal vertices. Two consecutive blocks of the same run have combined weight more than $q-r$. Pairing them in each run bounds the number in pairs by $2n/(q-r)$, with at most one unpaired block per run.

Select the members delimiting the blocks and the exceptional gaps, including the first and last members. If there is only one member select it and treat its complement as a single exceptional region. The number $N$ of selected members, and the total number of blocks and exceptional regions, are each at most $20A$. This follows from $q\ge4r$ and the bounds above, since there are at most $1+2n/q$ runs.

\subsection{Splitting at the first hit}\label{firsthit}

Consider a path hitting a selected member. From $x$, let $z$ be its first internal node on any selected member, and $i$ its position. Figure~\ref{fig:firsthit} illustrates the two obstacle sets. For the suffix from $z$ to $y$ keep the old obstacle and the old condition at $y$. This is a general count, since either $O$ is empty or $y\in O$. For the prefix take
\[
       O'=O\ \cup\ \bigcup\{\text{selected members}\}.
\]
It is connected, since every selected member reaches $y$, and both $x$ and $z$ lie on it. The open prefix avoids $O'$ by the choice of $z$, with one exception. Its first edge may itself run along a selected member to $z$, in which case $i=1$ and the prefix is the prescribed edge $xz$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.05cm,y=.95cm,font=\small]
\foreach \s in {0,7}{
 \begin{scope}[xshift=\s cm]
 \draw[navy,line width=1.45pt] (4.8,0)--(5.45,1.3) (4.8,0)--(5.45,-1.3);
 \node[navy,right] at (5.24,.82) {$O$};
 \foreach \y in {-1.65,0,1.65}{
 \ifnum\s=0
  \draw[navy,thick] (0,0) .. controls (1.3,\y) and (3.5,\y) .. (4.8,0);
 \else
  \draw[black!40,dashed] (0,0) .. controls (1.3,\y) and (3.5,\y) .. (4.8,0);
 \fi}
 \ifnum\s=0
 \draw[row] (0,0) .. controls (1.2,.65) and (1.65,.85) .. (2.4,0);
 \node[below] at (2.4,-1.42) {Prefix in the complement of $O'$};
 \else
 \draw[row] (2.4,0) .. controls (3.15,-1.15) and (3.64,-.52) .. (3.8,0)
 .. controls (3.96,.52) and (4.4,.51) .. (4.8,0);
 \node[primal] at (3.8,0) {};
 \node[below] at (2.4,-1.42) {Suffix in the complement of $O$};
 \fi
 \node[primal,label=left:$x$] at (0,0) {};
 \node[primal,label=right:$y$] at (4.8,0) {};
 \node[primal,label=above right:$z$] at (2.4,0) {};
 \end{scope}}
\end{tikzpicture}
\caption{A first hit at $z$. The prefix avoids the selected members up to $z$. The suffix may hit them again. Blue denotes the obstacle in each subproblem. Only open arcs must avoid it.}\label{fig:firsthit}
\end{figure}

For an ordinary prefix choose a compatible corner of $O'$ at $x$ and at $z$. At $x$ there are at most $N+1$ choices, since each new spoke subdivides the permitted interval at most once. At $z$ there are two, since $z$ is internal to just one selected member and misses $O$. The old ambient restriction, if any, is kept in both pieces. Concatenating two such pieces and erasing loops gives an admissible path. At any old endpoint with a prescribed corner the other piece cannot visit it internally, since the endpoint belongs to $O$. At the other endpoints no corner condition needs to be preserved. The same argument applies to the single-edge exception.

For fixed $i$ there are at most $Nj$ choices of hit node, by the geodesic estimate in Section~\ref{split}. Including the exceptional edge, there are at most $2(N+1)+1$ choices of prefix conditions per node. For both children the shorter-length induction hypothesis is therefore available. Applying~\eqref{fixedsplit} and summing bounds all paths hitting a selected member by
\[
  2N(2N+3)\sum_{j\ge1}\frac{\eta f}{10^5 A^2 j^5}\le\eta f.
\]
Only the prefix needed the selected members as obstacles. In particular no condition on later hits has to be recorded.

\subsection{Paths missing the selected members}

Every remaining path has open arc in a block or an exceptional region. Here $\ell>1$ rules out using a single edge between the endpoints. Each block contributes at most $f$ by the lens count just proved, since its height is $d$ and its rank is at most $W$ by Section~\ref{count}.

In an exceptional region the path misses the \emph{whole} family internally, since the region is a single gap, or the family has just one member. Add the entire family to $O$. This is again a connected obstacle. At either endpoint there are at most two new compatible corners in the region. Indeed, the gap lies between consecutive family spokes, and the old prescribed corner, if present, contains all the family spokes. Only the gap across the ends of that interval can be cut into two permitted parts. With one family member, its spoke cuts the old corner at most once.

For each of the at most four choices of corners the distance strictly increases if any path survives. A surviving geodesic of length $d$ could have been added to $\mathcal F$, contrary to maximality. Thus the general count for smaller excess, together with~\eqref{rise} and~\eqref{constants}, gives at most $\eta f$ paths per choice. For $e=0$ there are no such paths. Altogether the number is at most
\[
    \eta f+20A f+80A\eta f \le 100A f .
\]
This completes the induction and proves Proposition~\ref{simul}.\qed

\begin{theorem}\label{paths}
Let $J$ be a reduced triconnected plane graph on at most $n$ vertices, with $q\ge4r$ and $r\ge2$. Then $\log(2+P_r(J))=O(r\log(2+n/q))$.
\end{theorem}
\begin{proof}
Use Proposition~\ref{simul} without obstacles or ambient lens. We have $W=\ell$, $e\le\ell-1$ and $\log P=O(\log A)$. Summing~\eqref{potential} with the factor $100A$ over $\ell=1,\ldots,r$ gives the result.
\end{proof}

Theorem~\ref{paths} and Lemma~\ref{normalise} prove Proposition~\ref{preprocess}, completing the proof of Theorem~\ref{main}.

\section{Conclusions}

Whether treewidth on planar graphs admits a polynomial-time algorithm or is NP-hard remains open. Short of hardness or a polynomial algorithm, whether an algorithm running in time $2^{o(\sqrt n)}$ exists is a natural open question. $2^{O(\sqrt n)}$ seemed to be the ``natural'' running time for most NP-hard problems on planar graphs. However, since ETH was refuted \cite{Ant26,OAI26}, we no longer know such algorithms to be tight. $2^{O(\sqrt n)}$ still seems like a more natural ``correct'' complexity for treewidth of planar graphs than $2^{O(\sqrt n\log\log n)}$ was. Unfortunately, alternative hypotheses to ETH such as SH \cite{MIT26} are not able to distinguish polylogarithmic factors in the exponent, so even an NP-hardness proof for planar treewidth (with low blowup) would not (conditionally) settle this.


\begin{thebibliography}{99}
\small\raggedright
\bibitem{Ant26} Anthropic. A $2^{o(n)}$ time algorithm for 3-SAT. Hexagon:2610.00577v1, October 2026. Dated
October 26, 2026.

\bibitem{acp}
S.~Arnborg, D.~G. Corneil and A.~Proskurowski.
Complexity of finding embeddings in a $k$-tree.
\emph{SIAM Journal on Algebraic and Discrete Methods} 8 (1987), 277--284.

\bibitem{baker}
B.~S. Baker.
Approximation algorithms for NP-complete problems on planar graphs.
\emph{Journal of the ACM} 41 (1994), 153--180.
\href{https://doi.org/10.1145/174644.174650}{doi:10.1145/174644.174650}.

\bibitem{bbm}
V.~Bartier, N.~Bousquet and A.~E. Mouawad.
Galactic token sliding.
\emph{Journal of Computer and System Sciences} (2023).
\href{https://doi.org/10.1016/j.jcss.2023.03.008}{doi:10.1016/j.jcss.2023.03.008}.

\bibitem{bd}
P.~Bellenbaum and R.~Diestel.
Two short proofs concerning tree-decompositions.
\emph{Combinatorics, Probability and Computing} 11 (2002), 541--547.
\href{https://doi.org/10.1017/S0963548302005369}{doi:10.1017/S0963548302005369}.

\bibitem{bls}
P.~Berg\'e, V.~Limouzy and N.~Schivre.
Output-linear time enumeration of potential maximal cliques.
\href{https://doi.org/10.48550/arXiv.2610.19850}{arXiv:2610.19850}, 2026.

\bibitem{cubic}
H.~L. Bodlaender, \'E.~Bonnet, L.~Jaffke, D.~Knop, P.~T. Lima, M.~Milani\v{c}, S.~Ordyniak, S.~Pandey and O.~Such\'y.
Treewidth is NP-complete on cubic graphs.
\emph{Electronic Journal of Combinatorics} 32(3) (2025), \#P3.36.
\href{https://doi.org/10.37236/13205}{doi:10.37236/13205}.

\bibitem{bfkkt}
H.~L. Bodlaender, F.~V. Fomin, A.~M.~C.~A. Koster, D.~Kratsch and D.~M. Thilikos.
On exact algorithms for treewidth.
\emph{ACM Transactions on Algorithms} 9(1) (2012), Article 12.
\href{https://doi.org/10.1145/2390176.2390188}{doi:10.1145/2390176.2390188}.

\bibitem{bk06}
H.~L. Bodlaender and A.~M.~C.~A. Koster.
Safe separators for treewidth.
\emph{Discrete Mathematics} 306 (2006), 337--350.
\href{https://doi.org/10.1016/j.disc.2005.12.017}{doi:10.1016/j.disc.2005.12.017}.

\bibitem{iwpec}
H.~L. Bodlaender, L.~Cai, J.~Chen, M.~R. Fellows, J.~A. Telle and D.~Marx.
Open problems in parameterized and exact computation---IWPEC 2006.
Technical Report UU-CS-2006-052, Utrecht University, 2006.

\bibitem{bflpst}
H.~L. Bodlaender, F.~V. Fomin, D.~Lokshtanov, E.~Penninkx, S.~Saurabh and D.~M. Thilikos.
(Meta) kernelization. \emph{Journal of the ACM} 63(5) (2016), Article 44.

\bibitem{bk}
H.~L. Bodlaender and T.~Kloks.
Efficient and constructive algorithms for the pathwidth and treewidth of graphs.
\emph{Journal of Algorithms} 21 (1996), 358--402.

\bibitem{bf}
H.~L. Bodlaender and B.~van Antwerpen-de Fluiter.
Reduction algorithms for graphs of small treewidth.
\emph{Information and Computation} 167 (2001), 86--119.

\bibitem{bmt}
V.~Bouchitt\'e, F.~Mazoit and I.~Todinca.
Chordal embeddings of planar graphs.
\emph{Discrete Mathematics} 273 (2003).
\href{https://doi.org/10.1016/S0012-365X(03)00230-9}{doi:10.1016/S0012-365X(03)00230-9}.

\bibitem{bt}
V.~Bouchitt\'e and I.~Todinca.
Treewidth and minimum fill-in: grouping the minimal separators.
\emph{SIAM Journal on Computing} 31 (2001), 212--232.

\bibitem{btlist}
V.~Bouchitt\'e and I.~Todinca.
Listing all potential maximal cliques of a graph.
\emph{Theoretical Computer Science} 276 (2002), 17--32.

\bibitem{ladder}
S.~Chaplick, S.~Kelk, R.~Meuwese, M.~Mihal\'ak and G.~Stamoulis.
Snakes and ladders: a treewidth story.
In \emph{WG 2023}, LNCS 14093, Springer, 187--200.
\href{https://arxiv.org/abs/2302.10662}{arXiv:2302.10662}.

\bibitem{cks}
C.~Chekuri, S.~Khanna and F.~B. Shepherd.
Multicommodity flow, well-linked terminals, and routing problems.
In \emph{STOC 2005}, ACM.
\href{https://doi.org/10.1145/1060590.1060618}{doi:10.1145/1060590.1060618}.

\bibitem{cnps}
C.~Chekuri, G.~Naves, J.~Poremba and F.~B. Shepherd.
Uncrossed multiflows and applications to disjoint paths.
In \emph{APPROX/RANDOM 2026}, LIPIcs 392, article~12; \href{https://arxiv.org/abs/2511.00254}{arXiv:2511.00254}.
\href{https://doi.org/10.4230/LIPIcs.APPROX/RANDOM.2026.12}{doi:10.4230/LIPIcs.APPROX/RANDOM.2026.12}.

\bibitem{dpbf}
F.~Dorn, E.~Penninkx, H.~L. Bodlaender and F.~V. Fomin.
Efficient exact algorithms on planar graphs: exploiting sphere cut decompositions.
\emph{Algorithmica} 58 (2010), 790--810.
\href{https://doi.org/10.1007/s00453-009-9296-1}{doi:10.1007/s00453-009-9296-1}.

\bibitem{fktv}
F.~V. Fomin, D.~Kratsch, I.~Todinca and Y.~Villanger.
Exact algorithms for treewidth and minimum fill-in.
\emph{SIAM Journal on Computing} 38 (2008), 1058--1079.

\bibitem{ftv}
F.~V. Fomin, I.~Todinca and Y.~Villanger.
Large induced subgraphs via triangulations and CMSO.
\emph{SIAM Journal on Computing} 44 (2015), 54--87.
\href{https://doi.org/10.1137/140964801}{doi:10.1137/140964801}.

\bibitem{fv}
F.~V. Fomin and Y.~Villanger.
Treewidth computation and extremal combinatorics.
\emph{Combinatorica} 32 (2012), 289--308.
\href{https://doi.org/10.1007/s00493-012-2536-z}{doi:10.1007/s00493-012-2536-z}.

\bibitem{frederickson}
G.~N. Frederickson.
Fast algorithms for shortest paths in planar graphs, with applications.
\emph{SIAM Journal on Computing} 16 (1987), 1004--1022.
\href{https://doi.org/10.1137/0216064}{doi:10.1137/0216064}.

\bibitem{gajarsky}
J.~Gajarsk\'y, P.~Hlin\v{e}n\'y, J.~Obdr\v{z}\'alek, S.~Ordyniak, F.~Reidl, P.~Rossmanith, F.~S\'anchez Villaamil and S.~Sikdar.
Kernelization using structural parameters on sparse graph classes.
\emph{Journal of Computer and System Sciences} 84 (2017), 219--242.
\href{https://doi.org/10.1016/j.jcss.2016.09.002}{doi:10.1016/j.jcss.2016.09.002}; \href{https://arxiv.org/abs/1302.6863}{arXiv:1302.6863}.

\bibitem{ft}
F.~V. Fomin and D.~M. Thilikos.
New upper bounds on the decomposability of planar graphs.
\emph{Journal of Graph Theory} 51 (2006), 53--81.

\bibitem{gavril}
F.~Gavril. The intersection graphs of subtrees in trees are exactly the chordal graphs.
\emph{Journal of Combinatorial Theory, Series B} 16 (1974), 47--56.

\bibitem{gktz}
A.~Grigoriev, Y.~Kobayashi, H.~Tamaki and T.~C. van der Zanden.
A polynomial delay algorithm generating all potential maximal cliques in triconnected planar graphs.
In \emph{IPEC 2025}, LIPIcs 358, 21:1--21:17.
\href{https://doi.org/10.4230/LIPIcs.IPEC.2025.21}{doi:10.4230/LIPIcs.IPEC.2025.21}.

\bibitem{gm}
M.~Grohe and D.~Marx.
On tree width, bramble size, and expansion.
\emph{Journal of Combinatorial Theory, Series B} 99 (2009), 218--228.
\href{https://doi.org/10.1016/j.jctb.2008.06.004}{doi:10.1016/j.jctb.2008.06.004}.

\bibitem{gutamaki}
Q.-P. Gu and H.~Tamaki.
Optimal branch-decomposition of planar graphs in $O(n^3)$ time.
\emph{ACM Transactions on Algorithms} 4(3) (2008), Article 30.
\href{https://doi.org/10.1145/1367064.1367070}{doi:10.1145/1367064.1367070}.

\bibitem{ht}
J.~E. Hopcroft and R.~E. Tarjan.
Dividing a graph into triconnected components.
\emph{SIAM Journal on Computing} 2 (1973), 135--158.
\href{https://doi.org/10.1137/0202012}{doi:10.1137/0202012}.

\bibitem{kt}
F.~Kammer and T.~Tholey.
Approximate tree decompositions of planar graphs in linear time.
\emph{Theoretical Computer Science} 645 (2016), 60--90.
\href{https://doi.org/10.1016/j.tcs.2016.06.040}{doi:10.1016/j.tcs.2016.06.040}.

\bibitem{ksw}
S.~Kelk, G.~Stamoulis and T.~Wu.
Treewidth distance on phylogenetic trees.
\emph{Theoretical Computer Science} 731 (2018), 99--117.

\bibitem{kenig}
B.~Kenig. Enumerating small potential maximal cliques with fixed-parameter delay.
\href{https://arxiv.org/abs/2610.24856}{arXiv:2610.24856}, 2026.

\bibitem{kinnersley}
N.~G. Kinnersley.
The vertex separation number of a graph equals its path-width.
\emph{Information Processing Letters} 42 (1992), 345--350.
\href{https://doi.org/10.1016/0020-0190(92)90234-M}{doi:10.1016/0020-0190(92)90234-M}.

\bibitem{korhonen}
T.~Korhonen.
A single-exponential time 2-approximation algorithm for treewidth.
\emph{SIAM Journal on Computing}; preliminary version in FOCS 2021.
\href{https://doi.org/10.1137/22M147551X}{doi:10.1137/22M147551X}; \href{https://arxiv.org/abs/2104.07463}{arXiv:2104.07463}.

\bibitem{kl}
T.~Korhonen and D.~Lokshtanov.
An improved parameterized algorithm for treewidth.
In \emph{STOC 2023}, ACM, 528--541.
\href{https://arxiv.org/abs/2211.07154}{arXiv:2211.07154}.

\bibitem{lagergren}
J.~Lagergren.
Upper bounds on the size of obstructions and intertwines.
\emph{Journal of Combinatorial Theory, Series B} 73 (1998), 7--40.
\href{https://doi.org/10.1006/jctb.1997.1788}{doi:10.1006/jctb.1997.1788}.

\bibitem{lpps}
D.~Lokshtanov, M.~Pilipczuk, M.~Pilipczuk and S.~Saurabh.
Highly unbreakable graph with a fixed excluded minor are almost rigid.
\href{https://arxiv.org/abs/2210.14629}{arXiv:2210.14629}, 2022.

\bibitem{MIT26} MIT Hardness Group, J.~Brunner, E.~D.~Demaine, F.~Frei, T.~Gomez, M.~Hecher,
J.~Li, J.~Lynch. ETH is dead, long live SH. arXiv:2611.02650v2, 2026.

\bibitem{marchand}
B.~Marchand, S.~Will, S.~J. Berkemer, Y.~Ponty and L.~Bulteau.
Automated design of dynamic programming schemes for RNA folding with pseudoknots.
\emph{Algorithms for Molecular Biology} 18 (2023).
\href{https://doi.org/10.1186/s13015-023-00229-z}{doi:10.1186/s13015-023-00229-z}.

\bibitem{mazoit}
F.~Mazoit.
Listing all the minimal separators of a 3-connected planar graph.
\emph{Discrete Mathematics} 306 (2006).
\href{https://doi.org/10.1016/j.disc.2005.12.007}{doi:10.1016/j.disc.2005.12.007}.

\bibitem{reed}
B.~A. Reed.
Tree width and tangles: a new connectivity measure and some applications.
In \emph{Surveys in Combinatorics 1997}, Cambridge University Press, 87--162.
\href{https://doi.org/10.1017/CBO9780511662119.006}{doi:10.1017/CBO9780511662119.006}.

\bibitem{OAI26} OpenAI. The Exponential Time Hypothesis is false, October 2026. Dated October 17, revised October 25, 2026. Publicly announced October 26, 2026: \url{https://openai.com/index/building-scientific-understanding-with-academic-communities/}

\bibitem{rs2}
N.~Robertson and P.~D. Seymour.
Graph minors. II. Algorithmic aspects of tree-width.
\emph{Journal of Algorithms} 7 (1986), 309--322.
\href{https://doi.org/10.1016/0196-6774(86)90023-4}{doi:10.1016/0196-6774(86)90023-4}.

\bibitem{rs7}
N.~Robertson and P.~D. Seymour.
Graph minors. VII. Disjoint paths on a surface.
\emph{Journal of Combinatorial Theory, Series B} 45 (1988), 212--254.
\href{https://doi.org/10.1016/0095-8956(88)90070-6}{doi:10.1016/0095-8956(88)90070-6}.

\bibitem{gm10}
N.~Robertson and P.~D. Seymour.
Graph minors. X. Obstructions to tree-decomposition.
\emph{Journal of Combinatorial Theory, Series B} 52 (1991), 153--190.

\bibitem{ratcatcher}
P.~D. Seymour and R.~Thomas. Call routing and the ratcatcher.
\emph{Combinatorica} 14 (1994), 217--241.

\bibitem{thomas}
R.~Thomas.
A Menger-like property of tree-width: the finite case.
\emph{Journal of Combinatorial Theory, Series B} 48 (1990), 67--76.
\href{https://doi.org/10.1016/0095-8956(90)90130-R}{doi:10.1016/0095-8956(90)90130-R}.

\bibitem{previous}
T.~C. van der Zanden.
Computing the treewidth of planar graphs in time $2^{O(\sqrt n\log\log n)}$.
Previous version of this paper, 7 December 2026.
\href{https://hexagonmath.org/2612.00702v1}{Hexagon 2612.00702v1}.
\end{thebibliography}
\end{document}